\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[letterpaper,hmargin=1.0in,top=1.0in,bottom=1.0in,headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{enumitem,booktabs,needspace}
\usepackage[bookmarksnumbered=true,hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\bookmarksetup{open,openlevel=1}
\makeatletter
\newcommand{\resultmark}[1]{\bookmark[level=2,dest=\@currentHref]{#1}}
\makeatother
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\setlist{leftmargin=1.85em,topsep=.25em,itemsep=.2em,parsep=0pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\newcommand{\F}{\mathbb F}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\eps}{\varepsilon}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\cir}{\iota}
\newcommand{\del}{\smallsetminus}
\newcommand{\loss}{\mathcal L}
\newcommand{\ol}{\overline}
\newcommand{\casehead}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent\textit{#1.}\enspace}
\newcommand{\projlist}{\pi}
\newcommand{\bk}{B_Q(V)}
\newcommand{\ssy}{\sigma_p(t)}
\newcommand{\logb}{\log_2}
\newcommand{\cP}{\mathcal P}
\newcommand{\cC}{\mathcal C}
\newcommand{\dd}{\mathrm d}
\newcommand{\codim}{\operatorname{codim}}

\title[Graded injectivity for products of bases]{Graded injectivity for products of bases\\
and the Alon--Jaeger--Tarsi problem}

\author{Amir Jafari}
\address{New Uzbekistan University, Department of Mathematics, Tashkent, Uzbekistan}
\email{a.jafari@newuu.uz}
\subjclass[2020]{Primary 05E40, 11T06. Secondary 05B35, 13D02, 52C35}
\keywords{Alon--Jaeger--Tarsi conjecture, nowhere-zero vectors, finite fields,
polynomial interpolation, truncated polynomial rings, matroid partition, de Rham cohomology, Tate resolutions}
\date{}
\hypersetup{
 pdftitle={Graded injectivity for products of bases and the Alon--Jaeger--Tarsi problem},
 pdfauthor={Amir Jafari},
 pdfsubject={Algebraic combinatorics and polynomials over finite fields},
 pdfkeywords={Alon--Jaeger--Tarsi conjecture, finite fields, interpolation, matroids, central polynomial spaces, Tate resolutions},
 pdfdisplaydoctitle=true}
\begin{document}

\begin{abstract}
Let $P$ be the product of $r\ge2$ bases of linear forms in characteristic
$p$, and let $Q=p^e$. We study multiplication by $P$ modulo the
$Q$th powers of the variables. For two bases and $Q\ge4$ the sharp
uniform lower bound on the degree of a nonzero annihilator is $Q-3$.
Thus points avoiding one prescribed value per coordinate of two
invertible maps over $\mathbb F_Q$ determine polynomials through degree $Q-4$.

For integers $t,d\ge1$, multiplication by $P^t$ at truncation $p$ is
injective through degree $d$ if $p>2(r-1)(t+d)$. In particular,
$p\ge4r-3$ suffices for degree-zero Alon--Jaeger--Tarsi avoidance
for $r$ arbitrary bases in every dimension. The allowed points affinely
span the space. For two bases over $\mathbb F_p$ with $p\ge5$, this
holds with $(p-3)/2$ forbidden values per coordinate. We apply a Tate
resolution to the central polynomial space used by Wang and Yang.

If $p\ge5r-4$, then $P\ell_1\cdots\ell_{p-2r}\ne0$ at truncation $p$
for all nonzero linear forms $\ell_i$. This degree bound for split
multipliers is sharp even in the plane.

For arbitrary multipliers we attain the sharp degree $Q-2r$ over proper
extensions when $p\ge2r-1$, and over prime fields when
$p\ge(\tfrac52+o(1))r\log_2 r$. For primes $p\ge7$ we classify
vanishing products and affine covers for lists reducible to a union of
two independent sets by at most $(3p-11)/2$ deletions. This threshold
is sharp.
\end{abstract}

\maketitle
\section{How much do the allowed points determine?}\label{intro}

Let $M$ be an invertible matrix over $\F_Q$. The Alon--Jaeger--Tarsi
problem asks for a vector $x$ such that all coordinates of $x$ and
$Mx$ are nonzero. More generally, prescribe a value to avoid in each
coordinate and let
\[
 U_{a,b}(M)=\{x\in\F_Q^n:x_i\ne a_i,\ (Mx)_i\ne b_i\ \text{for all }i\}.
\]
Nonemptiness says exactly that evaluation on this set distinguishes
constants. What is the largest degree for which it always distinguishes
polynomials?

\begin{theorem}[Two maps]\label{ajt}
\resultmark{Theorem 1.1. Two maps}
Let $Q\ge4$, $n\ge1$, $M\in\mathrm{GL}_n(\F_Q)$ and $a,b\in\F_Q^n$.
The values on $U_{a,b}(M)$ determine every polynomial of total degree
at most $Q-4$, and
\[
 |U_{a,b}(M)|\ge
 \max\left\{\binom{n+Q-4}{n},\ Q^{\,n(Q-3)/(Q-1)}\right\}.
\]
In every dimension $n\ge2$ the degree is best possible, even for $a=b=0$.
\end{theorem}

At $Q=4$ this gives existence. At $Q=5$ it says that the allowed
points affinely span the whole space. The obstruction at the next
degree in every field comes from the same plane configuration.

The lines through the origin in the plane satisfy the identity
\begin{equation}\label{pencil}
             y\prod_{c\in\F_Q}(x-cy)=x^Qy-xy^Q .
\end{equation}
Take $x,y$ for the first basis and any two other factors for the
rows of $M$. At every point of $U_{0,0}(M)$ these four factors are
nonzero, while the right side vanishes. The product of the remaining
$Q-3$ factors is therefore a nonzero polynomial vanishing on the
allowed set. In higher dimensions extend $M$ by the identity.

\subsection{Why multiplication?}

The polynomial
\[
       F(x)=\prod_{i=1}^n(x_i-a_i)\bigl((Mx)_i-b_i\bigr)
\]
has support $U_{a,b}(M)$. If a nonzero $f$ vanishes there, then $fF$ vanishes
on $\F_Q^n$. Following Alon and Tarsi \cite{AT}, we look for a monomial
in the highest homogeneous part of $fF$ with nonzero coefficient and
every exponent below $Q$. Such a monomial survives reduction by
$x_i^Q=x_i$, which would contradict vanishing on the entire space.
The highest homogeneous part of $F$ is independent of the forbidden
values. It is the product of the two bases given by the rows of $I$ and $M$.

Let $V$ be an $n$-dimensional space of linear forms over a field
$k$ of characteristic $p>0$. Write $V^*$ for its dual, so that
elements of $V$ are linear functions on $V^*$.
Set $Q=p^e$, $e\ge1$, and write
\[
 S=\Sym_k V,\qquad \bk=S/(v^Q:v\in V)=k[x_1,\ldots,x_n]/(x_1^Q,\ldots,x_n^Q)
\]
for any basis $x_1,\ldots,x_n$ of $V$. The two descriptions agree because the $Q$th power map
is additive. For a list $E$ of nonzero forms put $P_E=\prod_{z\in E}z$. Given an integer
$t\ge1$, we say that multiplication by $P_E^t$ is \emph{injective through degree $D$} if
\begin{equation}\label{map}
             \bk_d\xrightarrow{\ \times P_E^t\ }\bk_{d+t|E|}
                  \quad\text{is injective for every }0\le d\le D.
\end{equation}

We call $Q$ the truncation exponent. We require $k=\F_Q$ only for
statements about evaluation on the finite field. Lists count repeated
forms with their multiplicities, and $r\ge2$ is an integer. A list $E$
has \emph{density at most $r$} if
\[
                     |E\cap X|\le r\dim X\qquad(X\le V).
\]
By Edmonds' partition theorem \cite{Ed}, such a list splits into $r$
independent lists. Completing them to bases preserves any kernel
element in \eqref{map}. Thus a uniform bound for $r$ bases holds for
all lists of density at most $r$.

\subsection{The degree bounds}
Choose $2r\le Q$ factors of \eqref{pencil} and pair them into bases.
Their product has a nonzero annihilator of degree $Q-2r+1$ in $B_Q$.
This also proves sharpness for interpolation, as above. It works in higher dimensions by
adjoining common coordinates. Thus the natural target for $t=1$ is
$Q-2r$. For larger $t$, each occurrence of a form can impose $t$
forbidden values. The next results describe the cost in degree.

\begin{mainthm}\label{main:A}
\resultmark{Theorem A. Two and three bases}
Let $E$ have density at most $r$. Multiplication by $P_E$ is injective
through degree $Q-4$ for $r=2$ and $Q\ge4$, and through degree $Q-6$
for $r=3$ and $Q\ge16$.

More generally, multiplication by $P_E^t$ is injective in the indicated
degrees under either of the two field-size conditions in the same row.
The last column assumes $Q=p$.
\[
\begin{array}{@{}c c c c@{}}
\toprule
r&\text{Degrees}&\text{All prime powers}&\text{Prime fields}\\
\midrule
2 & d<Q-3t & Q\ge7t & 2p\ge13t\\
3 & d<Q-29t/5 & Q\ge15t & 2p\ge29t\\
\bottomrule
\end{array}
\]
For three bases, $p\ge5t$ and $Q\ge16t$ give the larger range $d<Q-5t$.
\end{mainthm}

\Needspace{13\baselineskip}
For many bases there are two distinct questions. If the desired
degree is given in advance, the characteristic need only grow
linearly with $r$.

\begin{mainthm}\label{main:B}
\resultmark{Theorem B. A prescribed degree}
Let $E$ have density at most $r$ and let $t,d\ge1$ be integers.
If
\[
                         p>2(r-1)(t+d),
\]
multiplication by $P_E^t$ in $B_p(V)$ is injective through degree $d$.
In fact, writing $s=t+d$, one has
$P_E^{s-1}\ell^{p-rs}\ne0$ for every nonzero $\ell\in V$.

For $t=1$, the bound $p\ge4r-3$ suffices for degrees zero and
one. Under this bound, $P_E$ remains nonzero after multiplication
by any $(p+1)/2-r$ nonzero linear forms.
\end{mainthm}

For degree-zero avoidance we take $d=1$. Thus $p>2(r-1)(t+1)$
permits $t$ forbidden values in each coordinate of each of $r$
invertible maps over $\F_p$. The allowed points even affinely span.
With one forbidden value, $p\ge4r-3$ includes three bases at $11$,
four at $13$ and five at $17$. For three bases at $11$ we can
exclude three additional affine hyperplanes and still find an allowed
point. The threshold $Q\ge16$ in Theorem~\ref{main:A} for three
bases concerns the higher degree $Q-6$.

For two bases we may take $t=(p-3)/2$ at every prime $p\ge5$.
This gives one, four and seven forbidden values per coordinate
at $5,11$ and $17$, respectively. The case $p=5$ also gives the
sharp interpolation degree in Theorem~\ref{ajt}.
That power bound is best possible over arbitrary coefficient
fields of characteristic $p$, as Proposition~\ref{optimal} shows.

If the desired degree grows with the field, the pencil suggests a
different question. Jafari and Moghaddamzadeh
\cite[Conjectures~1.5 and~1.6]{JM} ask for degree $Q-2r$ whenever
$p>2r-1$. The following gives this degree throughout that range
over proper extensions, including the boundary $p=2r-1$.

\begin{mainthm}\label{main:C}
\resultmark{Theorem C. The high degree bound}
Let $E$ have density at most $r$, put $u=r(t+1)$ and assume $p\ge u-1$.
Multiplication by $P_E^t$ is injective through degree $Q-u$ in either
of the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $e\ge2$.
\item $Q\ge C_t(r)$, where for each fixed $t$ one can take
\[
             C_t(r)=\left(\frac{t+4}{2}+o(1)\right)tr\logb r
              \qquad(r\to\infty).
\]
\end{enumerate}
\end{mainthm}

In part (ii) the leading constant in the prime-field bound for
$t=1$ is $5/2$. Lemma~\ref{parameters} gives the simpler sufficient
bound $2rt(t+1)\logb(2r)$ for every $r$. For two bases, the degree
$Q-2t-2$ in Theorem~\ref{main:C} is optimal over algebraically closed
fields (Proposition~\ref{optimal}).
The two projections in Section~\ref{double} give smaller finite
bounds. For instance, seven arbitrary bases at $p=71$ give the
sharp degree $57$. Section~\ref{finiteexamples} gives the parameters
for this and other explicit bounds.
For multipliers that split as products of linear forms,
Proposition~\ref{splitmult} reaches the full degree $p-2r$
under the linear condition $p\ge5r-4$.

When $p$ is small and $Q$ is large, one can still forbid a positive
fraction of the field in every coordinate.

\begin{mainthm}\label{main:D}
\resultmark{Theorem D. Several forbidden values}
There are constants $K_r=\frac12 r(\logb r+\logb\logb r+O(1))$ such that for every $p$
and every $E$ of density at most $r$, multiplication by $P_E^t$ is injective for
\[
                        d<Q-tK_r\qquad\text{if}\quad Q\ge3tK_r .
\]
\end{mainthm}

For instance, $t=\lfloor Q/(3K_r)\rfloor\ge1$ still allows recovery
of every polynomial of degree $d<2Q/3$ by Proposition~\ref{grid}.
Theorem~\ref{all} gives a finite version with explicit constants.

Two refinements appear where their hypotheses arise.
Theorem~\ref{main:E} counts multiplicities and directions separately.
For primes $p\ge7$, Theorem~\ref{main:F} classifies vanishing
products and affine covers among lists that reach density at most
two after at most $(3p-11)/2$ deletions. It
explains why the plane pencil persists beyond the sharp degree.

\subsection{Background}

Alon and Tarsi \cite{AT} proved existence over fields of nonprime
order. Nagy and Pach \cite{NP} proved the prime-field assertion for
$p>61$, $p\ne79$. Recent proofs for all primes at least seven include
those of Abdul-Hadi \cite{AH}, the first version of this paper
\cite{firstversion}, and Wu and Peng \cite{WP}. Wu and Peng also
obtain the sharp graded bound for two bases over these prime fields
and describe the first kernel. Wang and Yang \cite{WaY} settled
the remaining field of order five and proved affine avoidance.
We use their central polynomial complex to obtain the sharp
interpolation formula also at five.
Over $\F_3$, the bases $x,y$ and $x-y,x+y$ already cover the plane
by their zero sets.

The first version \cite{firstversion} developed the independent-set
argument for high degrees. The present paper adds the sharp graded
bound at five, the linear bound of Theorem~\ref{main:B} and the
classification in Theorem~\ref{main:F}. The proof of the linear
bound uses a periodic resolution to keep track of the corrections
needed when several copies of a form are added to the central
polynomial space. The same proof works for every $r$, including
the case of two bases in characteristic five.

The exterior constructions of Keevash \cite{K} and Zhou \cite{Z}
for additive bases motivate the two indices used below.
For several forbidden values see the matrix choosability problem
of DeVos \cite{DeVos} and the simultaneous avoidance theorem of
Nagy, Pach and Tomon \cite[Theorem~1.5]{NPT}. The digit method for
several maps appears in \cite{J2,JM}.

\subsection{Two ways to use a relation}
A kernel gives an identity
\[
               fP^t=\sum_i x_i^Q g_i,\qquad f\ne0.
\]
Reducing modulo a factor of $P$ makes the right side a relation
among powers. Trying to divide each $g_i$ by that factor encounters
two difficulties. The coefficients can change by a Koszul relation,
and different factors can become proportional in the quotient.
Sections~\ref{descent}--\ref{one} handle these difficulties in that
order. For two bases the resulting inequality is particularly simple.
In a suitable quotient some $s\ge1$ satisfies
\[
                  \deg f\ge Q-3+(s-1)(Q-7).
\]
This settles every $Q\ge7$. For many bases the weakest case is
$s=1$. We treat it separately by differentiating a polynomial vector
and counting the factors of its maximal minors.

For prescribed small degrees it is more efficient to move the
multiplier into the product. Section~\ref{tracesec} reduces to a
linear multiplier and passes to the space of relations among the
forms. A vanishing product forces a functional on a smaller
polynomial space. The same functional gives both the result at five
and the classification. The classification also uses the first
argument to control every proper flat.

\smallskip
\noindent
The proofs can be read in the following order. Section~\ref{transfers}
applies to every row of the table.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Question & Proof\\
\midrule
Two bases, $Q=4$ or $Q\ge7$ &
Sections~\ref{descent}--\ref{selection}\\
Two bases at five & Sections~\ref{tracesec}--\ref{linear}\\
Arbitrary characteristic and several forbidden values &
Sections~\ref{descent}--\ref{one}\\
Sharp degree for $r$ bases & Sections~\ref{descent}--\ref{double}\\
Prescribed degree and repeated powers & Sections~\ref{tracesec}--\ref{digits}\\
Classification over $\F_p$, $p\ge7$ &
Sections~\ref{descent}--\ref{selection}, \ref{tracesec}--\ref{central} and \ref{smallcover}\\
\bottomrule
\end{tabular}
\end{center}

\section{Interpolation, restriction and projection}\label{transfers}
\subsection{From a surviving coefficient to many points}

For $n\ge1$ and $M_1,\ldots,M_r\in\mathrm{GL}_n(\F_Q)$, let $E$ consist of their rows.
For sets $C_{ij}\subseteq\F_Q$ of size at most $t$ define
\[
        U=\{x\in\F_Q^n:(M_ix)_j\notin C_{ij}\ \text{for all }i,j\}.
\]
When zero is the only forbidden value, Jafari and Moghaddamzadeh
\cite[Theorem~1.9]{JM} obtain interpolation on the projective
nowhere-zero locus and on its normalized affine slices. We allow
different forbidden sets in every coordinate and bound the number
of points where two polynomials differ.

\begin{prop}[Interpolation and counting]\label{grid}
Suppose \eqref{map} holds through degree $0\le D<Q$. Evaluation on $U$
determines every polynomial of total degree at most $D$. In particular
$|U|\ge\binom{n+D}{n}$ and one may avoid any $D$ further affine hyperplanes.
Two distinct polynomials of degree at most $d\le D$ differ at no fewer than
\[
                          Q^{\,n-(rnt+d)/(Q-1)}
\]
points of $U$.

In fact if $rnt+d=a(Q-1)+b$, $0\le b<Q-1$, the latter bound
can be replaced by $(Q-b)Q^{n-a-1}$.
\end{prop}

\begin{proof}
We prove the quantitative assertion first. Injectivity in degree zero gives
$P_E^t\ne0$ in $\bk$, so $t<Q$. Enlarge each $C_{ij}$ to size $t$ if
necessary, which only shrinks $U$. For the nonzero difference $f$ of
two polynomials of degree at most $d$, form
\[
           G=f\prod_{i,j}\prod_{c\in C_{ij}}\bigl((M_ix)_j-c\bigr).
\]
The support of $G$ consists of the points of $U$ where $f$ is nonzero.
If $f_0$ is the highest homogeneous part of $f$, then $f_0P_E^t$ is
nonzero in $\bk$ by hypothesis. Thus some term of highest degree in
$G$ has all exponents below $Q$. Each substitution $x_i^Q=x_i$ lowers
the degree of the affected term, so the chosen term survives. Write
$\ol G$ for the resulting reduced polynomial.

If $x^\beta$ is the lexicographically leading monomial of $\ol G$,
successive applications of the univariate root bound to the leading
coefficients give at least $\prod_i(Q-\beta_i)$ nonzero values
\cite{BCPS}. For fixed sum, the product $\prod_i(Q-\beta_i)$ is minimized
by filling one exponent at a time to $Q-1$. Indeed, moving one
unit from a smaller positive exponent to a larger one below the
cap decreases the product. Here $\sum_i\beta_i\le\deg G\le rnt+d$.
Injectivity implies $rnt+d\le n(Q-1)$
by considering a nonzero form of degree $d$. We can thus first
increase the sum to $rnt+d$, giving $(Q-b)Q^{n-a-1}$.
Concavity of $\log(Q-b)$ gives $Q-b\ge Q^{1-b/(Q-1)}$.

In particular evaluation is injective. Comparing dimensions gives
$|U|\ge\binom{n+D}{n}$. To avoid the extra hyperplanes, evaluate the
product of their affine equations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ajt} from Theorem~\ref{main:A}]
Apply Proposition~\ref{grid} with $I,M$, $t=1$, $D=Q-4$ and the
prescriptions $a,b$. For $d=0$ the exponent in the support bound
is $n-2n/(Q-1)=n(Q-3)/(Q-1)$. The pencil \eqref{pencil} gives
sharpness.
\end{proof}

For example, for two maps over $\F_{13}$ and two forbidden values
per coordinate, Theorem~\ref{main:A} gives interpolation through
degree six. In dimension two the refined count for $d=0$ gives
at least $5\cdot13=65$ allowed points.

\subsection{Splitting a product}
We shall use the same elementary observation to select a quotient
and, later, to control the rank of minimal vanishing products.

\begin{lemma}[Splitting]\label{split}
Let $E$ be a list in $V$ and let $W\le V$. Let $E_W$ consist of the members of $E$ in $W$,
and let $\ol E$ consist of the images in $V/W$ of the other members. Suppose that $P_E^t$
kills a nonzero element of $\bk_d$. Then for some $0\le i\le d$, either $P_{E_W}^t$ kills a
nonzero element of $B_Q(W)_i$, or $P_{\ol E}^t$ kills a nonzero element of
$B_Q(V/W)_{d-i}$.
In particular, if multiplication by $P_{E_W}^t$ on $B_Q(W)$ and by $P_{\ol E}^t$ on
$B_Q(V/W)$ are both injective through degree $D$, then so is multiplication by $P_E^t$ on
$\bk$.
\end{lemma}

\begin{proof}
Choose a complement to $W$ and identify
$\bk=B_Q(W)\otimes B_Q(V/W)$. Consider the grading by degree in $W$.
For a nonzero kernel element $f$ of degree $d$, let $f_i$ be its
first nonzero component, of bidegree $(i,d-i)$. Let $\mu_W$ and
$\mu_{V/W}$ denote multiplication by $P_{E_W}^t$ and $P_{\ol E}^t$
in the respective factors. The component of $fP_E^t$ in $W$-degree
$i+t|E_W|$ gives
\[
                     (\mu_W\otimes\mu_{V/W})(f_i)=0 ,
\]
since each factor outside $W$ contributes its image in $V/W$ in
this degree. A tensor product of injective maps over $k$ is injective,
so at least one of the stated kernels is nonzero.
\end{proof}

\subsection{The cost of additional factors}\label{capacities}

For any list $A$ define its excess over density $r$ by
\[
                  m_r(A)=\max_{X\le V}\bigl(|A\cap X|-r\dim X\bigr).
\]
This is exactly the minimum number of deletions needed to attain density at most $r$.
Indeed, any deletion must remove at least that many labels. Conversely, partition into
$r$ independent sets and one further set of size at most $m_r(A)$ using matroid
union \cite{Ed} with $r$ copies of the represented matroid and a uniform matroid of
rank $m_r(A)$. The required inequality for a sublist $B$ is
$|B|\le r\rk B+\min\{|B|,m_r(A)\}$, which holds by taking $X=\Span B$.

\begin{prop}[Excess over the density bound]\label{excess}
Suppose that at truncation $Q$ multiplication by $P_E^t$ is injective through degree
$D<Q$ for every list $E$ of density at most $r$. For any list $A$ it is then injective
through degree $D-tm_r(A)$ with $E$ replaced by $A$.
\end{prop}
\begin{proof}
Write $A=E\sqcup B$ with $|B|=m_r(A)$ as above. If $0\ne f$ has degree at most
$D-t|B|$, the ordinary product $fP_B^t$ is nonzero of degree at most $D$, so it survives
truncation. Now multiply by $P_E^t$.
\end{proof}

For example, degree $p-4$ at density two implies that every list
vanishing in $B_p$ has $m_2\ge p-3$. The pencil attains equality.
We return to the lists just beyond this threshold in
Section~\ref{smallcover}.

\section{What a kernel forces on independent sets}\label{descent}
Suppose $fP_A^t=\sum x_i^Q g_i$. Reducing modulo a factor $z$ of
$P_A$ says that the coefficients give a relation in the quotient by
$z$. In two variables there is only one remaining power, so its
coefficient has to vanish modulo $z$. In higher dimension it can
be part of a nontrivial relation. We keep track of the successive
relations by exterior powers and of the simultaneous reductions by
independent sets.

\subsection{Weighted lists}
A \emph{weighted list} $A$ consists of nonzero forms $z_i\in V$, called \emph{labels} or
\emph{directions}, with positive integral weights $a_i$. It is \emph{simple} if its labels are
pairwise nonproportional. Combining the proportional entries of a list $E$ of forms gives a
simple weighted list, whose weights are the multiplicities. Put
\[
             N=\sum_i a_i,\qquad b_i=ta_i,\qquad P_A=\prod_i z_i^{a_i}.
\]
Thus $b_i$ is the exponent of $z_i$ in $P_A^t$. We write $b_z$ for the exponent of a label $z$.
In a contraction we project away the span of the contracted labels and drop zero images.
We retain the individual weights on parallel images until a separate reduction removes
them. We allow the ambient space to exceed the span of the list.

\subsection{Two degrees}
Call an independent subset of the labels a \emph{face}. Fix an order
on the labels. At each face we take two quotients, one for the
polynomials and one for the exterior powers.

Let $V'\subset S_Q$ be the linear span of the $Q$th powers and write $z_i'=z_i^Q$.
Subset ranks agree in $V$ and $V'$ because minors are raised to the $Q$th power. This
agreement persists in quotients by corresponding spans. For a face $J$ put
\[
 S_J=S/(z_i^{b_i}:i\in J),\qquad V'_J=V'/\Span(z_i':i\in J).
\]
For each $s\ge0$ take the cochain complex
\begin{equation}\label{row}
           C_s^j(A)=\bigoplus_{\substack{|J|=j\\J\ {\rm independent}}}
                        S_J\otimes\bigwedge^s V'_J .
\end{equation}
The map for adjoining $i$ is the quotient on both factors with sign
$(-1)^{|\{h\in J:h<i\}|}$. The two orders of adjoining a pair cancel. We call
$s$ the \emph{exterior degree} and $j$ the \emph{face degree}, and refer to the complex
$C_s(A)$ as \emph{row} $s$. Exterior vectors have polynomial degree zero in a row. Write
$H_s^j(A)_D$ for the cohomology in polynomial degree $D$, with negative indices giving zero.
We include the empty face. The group $H_0^0(A)$ is the intersection of the ideals
$(z_i^{b_i})$. For a simple list, unique factorization gives
\begin{equation}\label{base}
                           H_0^0(A)=(P_A^t)\subseteq S .
\end{equation}

Write $\partial$ for the face differential. For example, the first
map in row one is
\[
  S\otimes V'\longrightarrow
  \bigoplus_i S/(z_i^{b_i})\otimes(V'/kz_i').
\]
Its kernel consists of polynomial vectors whose image modulo each
$z_i^{b_i}$ is a multiple of $z_i'$. Higher rows are needed precisely
because the original coefficients may fail these simultaneous conditions.

\begin{lemma}[Detection by successive lifts]\label{detect}
Let $A$ be simple and $b_i\le Q$. If a nonzero element of $\bk_d$, $d<Q$, kills $P_A^t$,
then for some $s\ge1$,
\[
                  H_s^{s-1}(A)_{tN+d-sQ}\ne0,\qquad 2s-1\le n .
\]
\end{lemma}

\begin{proof}
At a face $J$, the map $V'_J\to S_J$ sending a $Q$th power to its
residue is well defined since $b_i\le Q$. Let $\kappa$ be its Koszul
differential, with no additional sign. It lowers $s$ by one, raises
polynomial degree by $Q$, and commutes with $\partial$ by naturality.
The complex in the $\kappa$ direction is exact in positive exterior
degrees. Indeed, extend $J$ to coordinates. The $Q$th powers of the
added coordinates form a regular sequence over $S_J$.

\casehead{Lift the relation}
Let $f$ be the nonzero homogeneous lift of the kernel element and put
$h=fP_A^t\ne0$ in $S$. We have $\partial h=0$ by \eqref{base}, and
$h=\kappa u_1$ for some $u_1\in C_1^0(A)$ by the kernel hypothesis.
As long as $\partial u_i\ne0$, choose a homogeneous lift $u_{i+1}$ with
\[
              \kappa u_{i+1}=\partial u_i,\qquad
              u_i\in C_i^{i-1}(A)_{tN+d-iQ}.
\]
This is possible because $\kappa\partial u_i$ is $\partial h$ for
$i=1$ and $\partial^2u_{i-1}$ thereafter. The process terminates
since the exterior degree is bounded by $n$.

\casehead{Choose a shortest sequence}
Let $u_1,\ldots,u_s$ be a shortest such sequence ending in
$\partial u_s=0$. If $s=1$, then $u_1$ is nonzero and there are
no boundaries in face degree zero. If $s>1$ and $u_s=\partial v$,
replace $u_{s-1}$ by $u_{s-1}-\kappa v$. Its $\kappa$-image is unchanged
and its face differential is zero. This shortens the sequence, a
contradiction. Thus $u_s$ represents the required nonzero class.
A face of size $s-1$ has $\dim V'_J=n-s+1$, which must be at least $s$.
\end{proof}

\casehead{The pencil as a first-row class}
Take four directions of \eqref{pencil} over $\F_Q$, $Q\ge4$, with
product $P$, and let $f$ be the product of the other $Q-3$ factors.
Then $fP=x^Qy-xy^Q$. The first lift is
$u_1=y\otimes x'-x\otimes y'$. Modulo $x-cy$ it becomes
$y\otimes(x'-cy')$, which maps to zero since $(x-cy)'=x'-cy'$.
Modulo $y$ it points along $y'$. Thus no second lift is needed.
Here $s=1$, $D=1$ and $N-D=3$. This is exactly the equality case
that the estimate in Section~\ref{twosec} must allow.

\subsection{What happens at one factor?}
Write $A\del z$ for deletion and $A/F$ for contraction by $\Span F$,
abbreviating $A/\{z\}$ to $A/z$. Put $V/z=V/kz$. A circuit is a
minimal dependent set. If a face $J$ avoids $z$ but spans it,
the expansion of $z$ in the basis $J$ singles out a unique circuit
in $J\cup\{z\}$. In rank two we can rescale a circuit to $x,y,x+y$.

Let $\ssy$ be the least total degree of a nonzero homogeneous relation
\begin{equation}\label{triangle}
             c_1x^t+c_2y^t+c_3(x+y)^t=0\quad\text{in }k[x,y].
\end{equation}
Write $\gamma=\ssy/t$. In particular $\sigma_p(1)=1$.

There are two useful maps involving deletion. Forgetting the faces
through $z$ works for arbitrary lists. Multiplication by $z^{b_z}$
goes the other way and accounts for the whole exponent. We will
always specify $z$ before finding out which alternative holds.

\begin{lemma}[Deletion without a degree shift]\label{free}
For any list, possibly with parallel labels, a nonzero $H_s^j(A)_D$ and a chosen $z$ give
either $H_s^j(A\del z)_D\ne0$ or $H_s^{j-1}(A/z)_{D-i}\ne0$ for some $0\le i<b_z$.
\end{lemma}

\begin{lemma}[Prescribed reduction]\label{prescribe}
Suppose $A$ is simple and $H_s^j(A)_D\ne0$. Fix any label $z$.
At least one of the following
groups is nonzero.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H_s^j(A\del z)_{D-b_z}$.
\item $H_{s-1}^j(A/z)_{D-i}$ for some $0\le i<b_z$.
\item $H_s^{j-\Delta}(A/F)_{D-\delta}$ for a circuit $F$ \emph{containing $z$}, of rank
$v\ge2$, and integers $\Delta,\delta$ such that either
\[
 \Delta=v,\quad\delta\ge0,\qquad\text{or}\qquad
 \Delta=v-1,\quad\delta\ge b_z,\quad\text{and }\delta\ge\ssy\text{ if }v=2 .
\]
\end{enumerate}
No bound on the exponents is required.
\end{lemma}

\begin{proof}[Proof of both lemmas]
Put $z$ last in the order, write $b=b_z$, and let $(-i)$ raise
polynomial degrees by $i$. We use repeatedly that a nonzero
cohomology group of a finitely filtered complex forces a nonzero
group in the same degree in some graded piece, by the long exact
sequence.

\casehead{Forgetting faces}
The kernel of $C_s(A)\to C_s(A\del z)$ is supported on faces
$J\cup\{z\}$ with $J$ independent modulo $z$. Filter it by powers
of $z$. For $0\le i<b$ the $i$th piece is $C_s(A/z)(-i)$ placed
one face degree higher. Indeed, extending $J\cup\{z\}$ to coordinates
identifies the scalar piece with
\[
 z^i S_{J\cup\{z\}}/z^{i+1}S_{J\cup\{z\}}
 \simeq \left(\Sym(V/z)/(\bar y^{\,b_y}:y\in J)\right)(-i).
\]
The identification by multiplication of lifts by $z^i$ respects
all face maps, and the exterior factor is already the required
quotient. Exactness gives Lemma~\ref{free}.

\casehead{Multiplying on the remaining faces}
The map $m\colon C_s(A\del z)(-b)\to C_s(A)$ given by
multiplication by $z^b$ on faces avoiding $z$ and zero elsewhere
commutes with the differential. If (i) fails, exactness forces
$H^j(\operatorname{Cone}(m))_D\ne0$. Recall that in the cone
the target occurs in its given degree and the source one degree
earlier, with differential $(v,u)\mapsto(\partial v+mu,-\partial u)$.

Group the terms by their face $J$ away from $z$. Those with
$z\in\Span J$ form a subcomplex, since enlarging $J$ preserves
spanning. A nonzero class must occur in this subcomplex or in the
quotient. We compute the quotient first.

\casehead{Faces not spanning $z$}
For each such $J$, put $R=S_J$, $U=V'_J$. The part of the
differential keeping $J$ fixed is, up to signs,
\[
 R(-b)\otimes\bigwedge^sU
 \xrightarrow{\ z^b\ } R\otimes\bigwedge^sU
 \longrightarrow (R/z^bR)\otimes\bigwedge^s(U/kz')
\]
in degrees $|J|-1,|J|,|J|+1$. The first arrow is injective
since $z$ completes $J$ to an independent set. The last is onto.
Only the middle cohomology remains, canonically
\[
             (R/z^bR)\otimes\bigwedge^{s-1}(U/kz'),
\]
via wedging a lift with $z'$. The remaining face maps are the
natural quotients. To see directly why this computes the cone
quotient, first divide out the left terms and their images, an
acyclic subcomplex. In the resulting two columns the kernels of
the surjections form a subcomplex with acyclic quotient. Both
acyclicity assertions follow by filtering by $|J|$, where the
paired maps are isomorphisms. Filtering the middle cohomology
by powers of $z$ as above gives $C_{s-1}(A/z)(-i)$, now without
a face shift. This is (ii).

\casehead{Faces spanning $z$}
The unique circuit $F$ stays the same as $J$ grows. We thus have
a direct sum indexed by $F$. Write $I=F\del z$, $U=\Span I$ and
$v=|I|\ge2$. The faces of this summand are $I\sqcup J_0$ with
$J_0$ independent in $A/F$. Filter by degree in $U$, counting
the shift $b$ on the source. The associated graded is the tensor
product of $C_s(A/F)$ with
\begin{equation}\label{pair}
 L_F(-b)\xrightarrow{\ z^b\ }L_F,\qquad
 L_F=\Sym U/(y^{b_y}:y\in I),
\end{equation}
in degrees $v-1,v$. Indeed, choose a complement of $U$ containing
$J_0$. This splits the scalar ring into $L_F$ and the ring of
the projected face. Changing the complement changes a lift by
terms of higher $U$-degree. Thus the identifications agree on
the graded pieces. The exterior factor already descends, and
ordering $I$ first gives the tensor product signs.

In fixed total degree the filtration is finite. By the K\"unneth formula over
$k$, a cokernel in degree $\delta\ge0$ lowers the face degree by
$v$, and a kernel in degree $\delta\ge b$ lowers it by $v-1$.
For $v=2$ a kernel element gives
$z^b g=y_1^{b_1}h_1+y_2^{b_2}h_2$ with $g\ne0$.
Rescale so $z=y_1+y_2$. Each exponent is at least $t$, so this
is a nontrivial relation \eqref{triangle} of degree $\delta$.
This proves (iii).
\end{proof}

\casehead{Why the circuit alternative is necessary}
Take the three labels $x,y,x+y$ with unit exponents in the plane.
In polynomial degree one, row zero has dimensions $2,3,0$ in face
degrees $0,1,2$. The first map is injective, so $H_0^1(A)_1$ has
dimension one. After deleting any label, the first map in polynomial
degree zero is the diagonal map $k\to k^2$, followed by the difference
map $k^2\to k$. Thus (i) fails, and (ii) would require negative exterior
degree. The triangle gives (iii) with $\Delta=\delta=1$.

\subsection{A binary calculation used twice}
For $t=1$ the triangle contributes exactly one degree. For higher
powers a Jacobian counts the forced factors. We will use precisely
the same observation to recognize a full pencil in Section~\ref{smallcover}.

\begin{lemma}[Two binary forms]\label{jac}
Let $A,B\in k[X,Y]$ be independent homogeneous forms of the same
degree $d<p$. For distinct directions $z$ suppose that
$z^{m_z}$ divides some nonzero constant linear combination of
$A,B$, with $m_z\ge1$. Then
\[
                    \sum_z(m_z-1)\le2d-2.
\]
\end{lemma}
\begin{proof}
The Jacobian $J=A_XB_Y-A_YB_X$ is nonzero. In the chart $Y=1$
Euler's identity gives $J=d(A_XB-AB_X)$. The nonconstant rational
function $A/B$ has degree below $p$, so has nonzero derivative
(the constants of differentiation in $k(X)$ are $k(X^p)$).
Using the given combination as the first row of a change of basis
multiplies $J$ by a nonzero constant. Its two derivatives show that
$z^{m_z-1}\mid J$. The factors are coprime and $\deg J=2d-2$.
\end{proof}

\begin{cor}\label{strings}
One has $t\le\ssy\le\floor{3t/2}$, with equality on the right
if $p\ge\floor{3t/2}$.
\end{cor}
\begin{proof}
Coefficients of degree $m=\floor{t/2}$ in \eqref{triangle} give
$3(m+1)>t+m+1$ unknowns versus equations. Thus a shortest
relation has degree $\delta\le t+m<2t$. Its three summands
are nonzero and any two are independent, since a common multiple
of two of the powers has degree at least $2t$. If $\delta<p$,
apply Lemma~\ref{jac} to the first two summands and use the third
as their negative sum. This gives $3(t-1)\le2\delta-2$, hence
$\delta\ge\floor{3t/2}$. The case $\delta\ge p$ is immediate
under the stated hypothesis.
\end{proof}

\section{How much degree can a projection lose?}\label{selection}
The quantity to bound is $N-D/t$. Deleting a label of weight $a$
in Lemma~\ref{prescribe}(i) subtracts $a$ from $N$ and $ta$ from
$D$, so it leaves this quantity unchanged. The difficulty is that
a contraction may identify many directions. We first measure what
can be lost in the \emph{final} quotient, then choose the initial
list so that every such quotient is inexpensive.

For a simple weighted list let $w_A(X)=\sum_{z_i\in X}a_i$ and
let $\ell_A(X)$ be the number of its labels in $X$.

\subsection{Two ways of counting projected labels}
For a simple weighted list $A$ and a subspace $X$, group the labels
outside $X$ according to their projective images in $V/X$.
In the projected list $\projlist_X A$ we give a class $G$ its full
weight $a_G=\sum_{i\in G}a_i$. In a sequence of reductions we can
guarantee the degree contribution of only a heaviest member of $G$.
For a nonnegative subadditive function $\phi$ on the positive integers,
write $\Phi_\phi(A)=\sum_i\phi(a_i)$. The corresponding losses are
\begin{align}
 \Xi_\phi(A;X)&=\sum_{z_i\in X}\phi(a_i)+
                \sum_G\left(\sum_{i\in G}\phi(a_i)-\phi(a_G)\right),\label{xi}\\
 \loss_A(X)&=w_A(X)+\sum_G(a_G-\max_{i\in G}a_i).\label{loss}
\end{align}

Thus $\Xi_\phi(A;X)=\Phi_\phi(A)-\Phi_\phi(\projlist_X A)$.
For $X\le Y$ we therefore have
\begin{equation}\label{nested}
       \Xi_\phi(A;Y)=\Xi_\phi(A;X)+\Xi_\phi(\projlist_X A;Y/X).
\end{equation}
Every contribution in \eqref{xi} is nonnegative. Adding a label to
$A$ cannot decrease $\Xi_\phi(A;X)$, since it either adds its cost,
forms a singleton class or joins an existing class by a merger.

\casehead{Example}
Modulo $X=kx$, the labels $y$ and $x+y$ have the same image. If
their weights are $3$ and $2$, the projected weight is $5$, while
the loss in \eqref{loss} is $2$. We therefore want
$\phi(3)+\phi(2)-\phi(5)\ge2$. For two bases we will use
\begin{equation}\label{ajtcost}
                         \phi(a)=\min\{a+1,4\}.
\end{equation}
In the example the drop in cost is $4+3-4=3$.

\begin{lemma}[Heaviest representatives]\label{rep}
Suppose $H\ge0$, all weights of $A$ are below $c$, and
\begin{equation}\label{repcond}
 \phi(y)\ge y+H,\qquad
 \phi(x)+\phi(y)-\phi(x+y)\ge y\quad(x\ge y\ge1,\ y<c).
\end{equation}
For $U\le X$, let $C$ be the sublist of $A$ obtained by choosing one
heaviest label in each nonzero class modulo $U$. Then
\begin{equation}\label{repbound}
       \Xi_\phi(A;X)\ge\Xi_\phi(C;X)+\loss_A(U)+H\ell_A(U).
\end{equation}
In particular $\Xi_\phi(A;X)\ge\loss_A(X)+H\ell_A(X)$.
\end{lemma}
\begin{proof}
Start from $C$ and restore the omitted labels one at a time.
Each label of weight $y$ in $U$ adds at least $y+H$. Any other
omitted label has a representative of weight at least $y$. Either
both lie in $X$, or the restored label joins a class modulo $X$
of current weight at least $y$. In both cases the increase is at least
$y$. This gives \eqref{repbound}. Take $U=X$ for the last assertion.
\end{proof}

\subsection{Selecting the initial quotient}

To control \eqref{loss} it is enough to arrange a bound on
\eqref{xi} for every subspace of one quotient. By Lemma~\ref{split}
we are free to choose that quotient in a counterexample of least
dimension, provided each restriction $E_W$ in $W$ stays in the class. When a list has parallel
members, combine their multiplicities before computing costs.

\begin{lemma}[Selection]\label{select}
Let $R>0$ and let $c$ be a positive integer. Let $\phi$ be nonnegative
and subadditive with $\phi(a)=R$ for $a\ge c$. Suppose a class of lists
closed under restriction satisfies one of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each list $E$ has density at most $r<c$ and
$\Phi_\phi(E)\le R\dim V$.
\item Each nonempty list $E$ satisfies $\Phi_\phi(E)<R\dim V$.
\end{enumerate}
If \eqref{map} fails in the class in some degree at most $d<Q$,
it fails in a degree $d'\le d$ on a nonempty simple weighted
quotient $A$ with all $a_i<c$ and
\begin{equation}\label{budget}
                 \Xi_\phi(A;X)\le R\dim X\qquad(X\le V).
\end{equation}
Here $V$ denotes the quotient space. In \textup{(i)} the inequality
is strict if $w_A(X)>r\dim X$. In \textup{(ii)} it is strict for
every nonzero $X$.
\end{lemma}
\begin{proof}
Take a failure in least ambient dimension, say for $E$ in $V_0$.
For $W\le V_0$ minimize
\[
                \Psi(W)=R\dim W+\Phi_\phi(\projlist_W E).
\]
Only finitely many values occur. We have
$\Psi(0)\le\Psi(V_0)$ with strict inequality in (ii).

In (i), among minimizers maximize $w_E(W)-r\dim W$ and then
minimize $\dim W$. These rules prefer $0$ to $V_0$ if both minimize.
In (ii) choose a minimizer of largest dimension. In either case $W$
is proper. Let $V=V_0/W$ and $A=\projlist_W E$. For the inverse
image $\widetilde X$ of $X\le V$, identity \eqref{nested} gives
\[
             \Psi(\widetilde X)-\Psi(W)=R\dim X-\Xi_\phi(A;X).
\]
Minimality proves \eqref{budget}. Equality makes $\widetilde X$
another minimizer. In (i) the tie-breaking rule then gives
$w_A(X)=w_E(\widetilde X)-w_E(W)\le r\dim X$, and in (ii) it forces
$X=0$. A label of weight $a\ge c$ would contribute $R$ on its
line, where the inequality must be strict. Hence every $a_i<c$.

Finally the restriction $E_W$ belongs to the class and has smaller
ambient dimension. Its multiplication map is injective through $d$.
Lemma~\ref{split} transfers the failure to $A$ in a degree $d'\le d$,
since combining proportional factors changes the product only by a
nonzero scalar. In particular $A$ is nonempty.
\end{proof}

We use (i) most often with $R=rL$ and $\phi(a)\le La$.
Then $\Phi_\phi(E)\le L|E|\le R\dim V$. The selected list $A$
need no longer have density at most $r$. The bound that replaces
density is \eqref{budget}.

For the cost \eqref{ajtcost}, conditions \eqref{repcond} hold with
$c=4$ and $H=1$. Indeed, for $x\ge y$ with $y<4$, if $x\ge3$
the drop on merging is $y+1$. For $x\le2$ the only pairs
$(x,y)$ are $(1,1),(2,1),(2,2)$, with drops $1,1,2$.
The cost is subadditive also when $y\ge4$. Thus for density two
we may use Lemma~\ref{select}(i) with $L=2$, $R=4$, and obtain
\begin{equation}\label{loss2}
              \loss_A(X)\le4\dim X-\ell_A(X).
\end{equation}

\subsection{From dimensions to degrees}
A circuit of rank $v$ contracts $v+1$ labels. The extra label will
save $H$ in \eqref{repbound}. There is one more saving if the
face degree falls by only $v-1$, since the kernel of \eqref{pair}
then contributes polynomial degree. We record the arithmetic in
a form that also allows the first dimension to cost less than the rest.

\begin{lemma}[Circuit estimate]\label{charge}
Suppose $B\ge a\ge2$. For a circuit step in Lemma~\ref{prescribe}(iii),
\begin{equation}\label{circuitcost}
             B(v-1)+a-\delta/t\le (B+a-\gamma)\Delta .
\end{equation}
\end{lemma}
\begin{proof}
If $\Delta=v$, the left side is at most $Bv$. Suppose $\Delta=v-1$.
For $v=2$ we have $\delta/t\ge\gamma$. For $v\ge3$ we have
$\delta/t\ge1$ and
\[
              (v-1)(a-\gamma)\ge 2a-3\ge a-1 .
\]
These are the required bounds.
\end{proof}

\begin{lemma}[Degree bound for one projection]\label{account}
Suppose for every subspace $Y$ spanned by labels of a simple list $A$,
\begin{equation}\label{budgetloss}
                 \loss_A(Y)\le K\dim Y-H(\ell_A(Y)-\dim Y)
\end{equation}
with $H\ge0$ and $K-H\ge2$. Then
\begin{equation}\label{balance}
       H_s^j(A)_D\ne0\quad\Longrightarrow\quad
       N-D/t\le Ks+\lambda j,\qquad\lambda=2K-H-\gamma .
\end{equation}
If \eqref{budgetloss} is strict for nonzero $Y$, so is \eqref{balance} for $j>0$.
\end{lemma}

\begin{proof}
\casehead{Choose an order}
Give heavier labels priority and break ties by a fixed order.
Apply Lemma~\ref{prescribe} at any label of the simple list.
After a contraction, restore simplicity by applying Lemma~\ref{free}
to a label parallel to one of higher priority, as often as necessary.
Call this operation \emph{simplification}. Each surviving label is
the image of an original label and keeps its weight and priority.

Continue until the list is empty or the simple list has reached
$(0,0)$. Every move gives a nonzero group and removes at least one
label. The final face degree is zero, since the empty list has
only the empty face. Count the single contractions in
Lemma~\ref{prescribe}(ii) and in Lemma~\ref{free} by $n_1$ and $n_2$,
respectively, and index the circuit steps by $F$. Tracking the two indices gives
\begin{equation}\label{resources}
              n_1\le s,\qquad n_2+\sum_F\Delta_F=j .
\end{equation}

\casehead{Look at the final quotient}
Let $Y$ be the span in the original space of all the contracted
labels. Two labels parallel at some stage stay proportional modulo
$Y$ unless both belong to $Y$. Consequently the highest-priority
member of a nonzero class modulo $Y$ can never be removed in a
simplification. It is either deleted with its full degree shift or
is present at the end. In the latter case \eqref{base} bounds the
terminal degree below by the sum of all remaining exponents. Circuit
steps contribute their own degree drops. Hence
\[
       D\ge t\sum_{G\bmod Y}\max_{i\in G}a_i+\sum_F\delta_F .
\]
Subtracting from the total weight as in \eqref{loss} gives
\begin{equation}\label{ledger}
               N-D/t\le\loss_A(Y)-\sum_F\delta_F/t .
\end{equation}

\casehead{Count dimensions and labels}
Each single contraction adds one dimension to $Y$. A circuit step
adds $v_F$ dimensions and accounts for $v_F+1$ new labels. Thus
\[
    \dim Y=n_1+n_2+\sum_F v_F,\qquad
    \ell_A(Y)-\dim Y\ge\#\{\text{circuit steps}\}.
\]
Using \eqref{budgetloss} in \eqref{ledger} now gives
\begin{align*}
 N-D/t &\le K(n_1+n_2)+\sum_F(Kv_F-H-\delta_F/t)\\
       &\le Kn_1+\lambda\Bigl(n_2+\sum_F\Delta_F\Bigr)\le Ks+\lambda j.
\end{align*}
The second line uses Lemma~\ref{charge} with $B=K$, $a=K-H$,
and $\lambda\ge K$. If $j>0$, then $Y\ne0$ by \eqref{resources},
so strictness in \eqref{budgetloss} persists.
\end{proof}

We will also use the following consequence of the proof. Adding
a constant $\eta\ge0$ to the right side of \eqref{budgetloss}
adds just $\eta$ to the right side of \eqref{balance}. Indeed the
loss estimate is applied only once, to the final $Y$ in \eqref{ledger}.

\begin{cor}[The degree of a kernel]\label{kerneldegree}
Let $A$ be simple with $b_i\le Q$ and assume that
$H_s^j(A)_D\ne0$ implies $N-D/t\le Ks+\lambda j$.
If multiplication fails in degree $d'<Q$, some $s\ge1$ satisfies
\begin{equation}\label{line}
 d'\ge Q-tK+(s-1)(Q-Q_0),\qquad Q_0=t(K+\lambda).
\end{equation}
If $Q\ge Q_0$, this gives $d'\ge Q-tK$. Still assuming $Q\ge Q_0$,
suppose $H_1^0(A)_D=0$ for $D\le tN-u$. Then injectivity holds
through $Q-u$ provided $1\le u\le Q$ and $Q+u>Q_0+tK$.
\end{cor}
\begin{proof}
Insert $j=s-1$, $D=tN+d'-sQ$ from Lemma~\ref{detect}.
For a failure with $d'\le Q-u$ the extra vanishing forces
$s\ge2$, giving $d'\ge 2Q-tK-Q_0>Q-u$.
\end{proof}

With Lemma~\ref{account} we have $Q_0=t(3K-H)-\ssy$.
In particular the same estimate handles all rows at $Q=Q_0$.

\subsection{Two bases and the Alon--Jaeger--Tarsi theorem}\label{twosec}

\begin{cor}[Two bases]\label{twobases}
Let $E$ have density at most two and let $Q\ge7$. Then multiplication by $P_E$ is injective
through degree $Q-4$.
\end{cor}

\begin{proof}
Suppose that injectivity fails through degree $Q-4$. Use
\eqref{ajtcost} and Lemma~\ref{select}(i) to pass to a failure
in degree $d'\le Q-4$ on a list satisfying \eqref{loss2}, with
$a_i<4$. Rewrite that estimate as
\[
            \loss_A(Y)\le3\dim Y-(\ell_A(Y)-\dim Y).
\]
Here $t=1$, $K=3$, $H=1$ and $\gamma=1$, so $\lambda=4$.
In particular \eqref{balance} reads $N-D\le3s+4j$. Since
$a_i<Q$, detection and \eqref{line} give
\[
                  d'\ge Q-3+(s-1)(Q-7)\ge Q-3 ,
\]
a contradiction.
\end{proof}

For $Q=4$ and two bases with products $X=\prod_i x_i$ and
$Y=\prod_i(Mx)_i$, we have $Y=(\det M)X$ modulo squares since
the permanent equals the determinant in characteristic two.
Squaring gives $XY^2=(\det M)^2X^3\ne0$ modulo fourth powers.
Hence $XY\ne0$. The only remaining field for two bases at $t=1$
is $Q=5$, treated in Corollary~\ref{twoliftpower}.

\section{Several bases in arbitrary characteristic}\label{one}

\subsection{Costs for an arbitrary number of bases}\label{binarysec}
We seek costs satisfying \eqref{repcond} with $\phi(a)\le La$ and
$\phi(a)=rL$ above a cutoff $c$. Before the cutoff, write
$\phi(a)=La-s_a$. The merger condition for $x\ge y$ becomes
$s_{x+y}\ge s_x+s_y+y$. To make $\phi$ as large as possible, start
with $s_1=0$ and impose just these inequalities. This gives
\begin{equation}\label{binary}
          s_1=0,\qquad s_a=\max_{1\le b\le a/2}(s_b+s_{a-b}+b).
\end{equation}

The numbers $s_a$ count the ones in the binary expansions of
$0,\ldots,a-1$ \cite{McI}. Only the recurrence and the estimate
\[
                  s_a\le f(a),\qquad f(a)=\tfrac12 a\logb a ,
\]
will be needed. For the estimate let $x=b/a\le1/2$.
The quantity $2(f(a)-f(b)-f(a-b))/a$ is the binary entropy of $x$,
which is at least $2x$ by concavity. Induction in \eqref{binary}
proves the estimate. At powers of two the bound is attained by
taking equal halves at each step.

For real $\alpha\ge2$, an integer $c>\alpha$ and $L\ge L_{\alpha,c}$ set
\begin{align}
 L_{\alpha,c}
   &=\max\left\{2,\ \max_{2\le a<c}\left(1+\frac{s_a}{a-1}\right),\
                       \max_{c\le a\le2c-2}\frac{s_a}{a-\alpha}\right\},\label{cut}\\
 \chi_{\alpha,c,L}(a)
   &=\begin{cases} La-s_a,&a<c,\\ \alpha L,&a\ge c.\end{cases}\label{cost}
\end{align}
The two maxima over $a$ control individual labels and mergers across the cutoff, respectively.
\begin{lemma}[Binary costs]\label{merge}
The function $\chi=\chi_{\alpha,c,L}$ is subadditive and satisfies
\begin{equation}\label{mergebound}
    \chi(y)\ge y+L-1,\qquad
    \chi(x)+\chi(y)-\chi(x+y)\ge y\qquad(x\ge y,\ y<c).
\end{equation}
Consequently for a list with all $a_i<c$,
\[
             \Xi_\chi(A;X)\ge\loss_A(X)+(L-1)\ell_A(X).
\]
\end{lemma}

\begin{proof}
For $y<c$, the first inequality is $(L-1)(y-1)\ge s_y$.
For the second, if $x+y<c$ use \eqref{binary}. If $x<c\le x+y$,
then $x+y\le2c-2$, and \eqref{cut} gives
\[
                 L(x+y-\alpha)\ge s_{x+y}\ge s_x+s_y+y .
\]
If $x\ge c$, the drop is $\chi(y)\ge y$. For $y\ge c$ both
arguments have cost $\alpha L$, so subadditivity holds in all
cases. Apply Lemma~\ref{rep} with $H=L-1$.
\end{proof}

\begin{theorem}[One projection]\label{all}
Let $E$ have density at most $r$. Choose an integer $c>r$ and a real
number $L\ge L_{r,c}$. Put
\[
 H=L-1,\qquad R=rL,\qquad K=R-H,\qquad
                    Q_0=t(3K-H)-\ssy .
\]
For $Q\ge Q_0$, multiplication by $P_E^t$ is injective for $d<Q-tK$.
\end{theorem}
\begin{proof}
If injectivity fails in degree $d<Q-tK$, apply
Lemma~\ref{select}(i) with $\phi=\chi_{r,c,L}$. Indeed,
$\phi(a)\le La$, and Lemma~\ref{merge} gives subadditivity.
We obtain a failure in degree $d'\le d$ on a simple list $A$
with $a_i<c$ and
\[
       \loss_A(X)+H\ell_A(X)\le \Xi_\phi(A;X)\le R\dim X .
\]
This is \eqref{budgetloss} with $K=R-H$, and $K-H=(r-2)L+2\ge2$.
Taking the line of each label shows that $a_i\le K$, so
$b_i\le tK<Q_0\le Q$. Now \eqref{line} gives $d'\ge Q-tK$,
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:D}]
Take $c=\ceil{r\logb(2r)}$. For $2\le a<c$ use that $f(a)/(a-1)$ increases.
For $c\le a<2c$ use
\[
             \frac{s_a}{a-r}\le\frac{\logb(2c)}{2(1-r/c)} .
\]
Both maxima in \eqref{cut} are at most $\frac12(\logb r+\logb\logb r)+O(1)$.
Choose $L$ at this upper bound, increasing the absolute constant to cover small $r$,
and set $K_r=1+(r-1)L$, which is $R-H$. Apply Theorem~\ref{all}, noting that
$Q_0\le3tK_r$.
\end{proof}

\begin{proof}[Proof of the table in Theorem~\ref{main:A}]
The first ten values of $s_a$ are $0,1,2,4,5,7,9,12,13,15$.
Substitution in \eqref{cut} and Theorem~\ref{all} gives
\[
 \begin{array}{@{}ccccc@{}}
 \toprule
 r&c&L_{r,c}&K&Q_0\\
 \midrule
 2&4&2&3&8t-\ssy\\
 3&6&12/5&29/5&16t-\ssy\\
 \bottomrule
 \end{array}
\]
The lower bound $\ssy\ge t$ gives the two field-size conditions
in all characteristics. In the prime ranges,
Corollary~\ref{strings} gives $\ssy=\floor{3t/2}$,
so the thresholds become $\ceil{13t/2}$ and $\ceil{29t/2}$.
When $t=1$ and $r=3$, the integral degrees $d<Q-29/5$ are
exactly $d\le Q-6$. The first prime power at least $15$ is $16$.
\end{proof}

\section{The first row and the Jacobian}\label{first}
In \eqref{line} every step beyond $s=1$ gains $Q-Q_0$ degrees.
When $tK$ is too large for the target $Q-u$, this gain can make
up the difference. The price is to exclude the first row directly.

The position $(s,j)=(1,0)$ in Lemma~\ref{detect} is particularly
simple. It has no incoming differential. A class is a homogeneous
polynomial vector $F\in S\otimes V'$ whose image modulo $z_i^{b_i}$
is a multiple of $z_i'$ for every $i$. The theorem below excludes
these vectors by a rank condition. Although our application uses
$z_i'=z_i^Q$, the proof needs only equality of subset ranks.

\Needspace{10\baselineskip}
\begin{theorem}[Logarithmic vanishing]\label{thm:log}
Let the pairwise nonproportional $z_i$ have partners $z_i'$ in a second space of the same
dimension, preserving the rank of every subset. Write $M=\sum_i b_i$ for positive integer
exponents $b_i$. Suppose $u$ is an integer with $2\le u\le p+1$ and
\begin{equation}\label{eq:mix}
                \sum_{z_i\in X}(b_i+1)<(u+1)\dim X\qquad(0\ne X\le V).
\end{equation}
Then any homogeneous polynomial $F$ with values in the second space such that
$z_i^{b_i}\mid z_i'\wedge F$ for all $i$ and $\deg F\le M-u$ is zero.
\end{theorem}

For $z_i'=z_i$ the quotient $F/\prod_iz_i^{b_i}$ is a logarithmic one-form on the
multiarrangement with multiplicities $b_i$ in the sense of Ziegler \cite{Zie}, and the theorem
asserts that there is no such form of degree at most $-u$. When also $b_i=1$, this is the density
bound of \cite[Theorem~7.1]{J}, where it is proved in the larger range $u\le2p-1$.

We adapt the argument of \cite[Sections~3--5]{J}. In the plane,
Lemma~\ref{jac} counted the factors of one determinant. Here we
take the maximal minors of $[F\mid J_F]$, where $J_F$ is the
Jacobian matrix. Each direction can cost one power under
differentiation, which accounts for $b_i+1$. If the matrix has
deficient rank, the minors split into two factors. To bound their
degrees we need a property that survives restriction.

\subsection{One inequality on proper subspaces}
For $X\le V$ let $\nu_X(G)$ denote the order in the ideal generated
by $X$, taking the minimum over components of a polynomial vector.
Equivalently this is the lowest degree in variables from a basis
of $X$ extended to coordinates. In particular
$\nu_X(hG)=\nu_X(h)+\nu_X(G)$ for a scalar $h$.

Suppose the theorem fails. Choose a divisor $P_0=\prod_z z^{b_z}$
of the given product of smallest degree $M$ admitting a nonzero
numerator $F$ as in the theorem. Only directions with $b_z>0$
are retained. We have $\deg F=M-u$, since otherwise we could remove
one factor. Also $F$ is primitive, meaning its components have no
common nonconstant factor. Dividing out a common irreducible factor
would allow us to remove that direction if present, or any direction
otherwise.

We may work in the spans of the surviving labels and their partners.
Indeed, expand in the variables complementary to the first span.
Each coefficient satisfies all the divisibilities, so positive
complementary degree contradicts the degree equality. A covector
annihilating the second span gives a component divisible by $P_0$
and hence zero. Denote the common dimension by $m$ and the number
of directions by $a$. By \eqref{eq:mix},
\begin{equation}\label{eps}
 b_z<u,\qquad m\ge2,\qquad \eps=(u+1)m-M-a\ge1 .
\end{equation}
Here $m=1$ would give $M<u$. For any proper subspace $X$ the same
coefficient argument, now for the labels in $X$, gives
$\nu_X(F)>\sum_{z\in X}b_z-u$, since a smaller or equal order
would furnish a numerator for a proper divisor. Thus
\begin{equation}\label{outside}
          \deg F-\nu_X(F)<\sum_{z\notin X}b_z\qquad(X\subsetneq V).
\end{equation}

In what follows we need only a primitive nonzero homogeneous vector
$G$ with positive weights $b_z$, the divisibilities
$z^{b_z}\mid z'\wedge G$, and \eqref{outside} with $G$ in place
of $F$. The labels must span, by applying the inequality to their
span if proper. We keep the rank agreement of the partners.
In dimension at least two, write
\[
      \delta_z=\ord_z(z'\wedge G)\ge b_z.
\]
This order is finite. Otherwise $G$ would point identically along
$z'$, hence would be a constant vector by primitivity, impossible
at any other label.

\begin{lemma}[Restriction after cancellation]\label{restrict}
Project the values of $G$ modulo $z'$, divide by $z^{\delta_z}$
and set $z=0$. After cancelling the common factor of the resulting
components, we again have data satisfying \eqref{outside} and
the divisibilities, in one less dimension.
\end{lemma}
\begin{proof}
Write $T$ for the projected vector and $G_0=(T/z^{\delta_z})|_{z=0}$,
which is nonzero by definition. Combine the labels $y\ne z$ having
the same direction $\bar y$ modulo $z$, adding their weights to
give $B_{\bar y}$. Their partners combine in the same way by rank
agreement. Every covector on the quotient killing $\bar y'$ pulls
back to one killing $z'$ and all the partners in this class. Its
value on $G$ is divisible by the product of the corresponding powers
of $y$. These factors are prime to $z$, so the product still divides
after division, giving $\bar y^{B_{\bar y}}\mid\bar y'\wedge G_0$.

For a proper subspace $\bar X$ lift to $X$ containing $z$.
The order drops by at most $\delta_z$ while the degree drops by
exactly $\delta_z$. Thus
\[
 \deg G_0-\nu_{\bar X}(G_0)
 \le\deg G-\nu_X(G)<\sum_{\bar y\notin\bar X} B_{\bar y}.
\]
Write $G_0=hG_1$ with $G_1$ primitive. Replace $B_{\bar y}$ by
$\max(0,B_{\bar y}-\ord_{\bar y}h)$, discarding zero weights.
The left side drops by $\deg h-\nu_{\bar X}(h)$. To compare
the right side, write $h=h_{\rm out}h_*$, where $h_{\rm out}$
collects just the powers removed outside $\bar X$. Its order
along $\bar X$ is zero. Thus the right side drops by
\[
 \deg h_{\rm out}=\deg h-\deg h_*
      \le\deg h-\nu_{\bar X}(h).
\]
The strict inequality therefore survives cancellation. The
divisibilities follow by division, and the retained labels still span.
\end{proof}

\subsection{A degree bound for exterior vectors}
For a space of linear forms $V$, contraction by $z\in V$ on
$\bigwedge^v V^*$ is denoted by $\cir_z$. Polynomial exterior
vectors have coefficients in $\Sym V$, including when the exterior
space is built on the partners.

\begin{lemma}[Tangency]\label{tangency}
Assume the conditions on $G$ above in dimension at least two.
Take $\rho_z=z$ for all labels or $\rho_z=z'$ for all labels.
If a nonzero homogeneous polynomial $v$-vector $E$ on the
corresponding dual space satisfies $z^\tau\mid\cir_{\rho_z}E$
for all $z$, where $v,\tau\ge1$, then
$\deg E\ge(2v-1)\tau$.
\end{lemma}
\begin{proof}
Fix a label $\lambda$. The planes through $\lambda$ containing
at least two other labels together span $V$. To see this, let $X$
be their span together with $\lambda$, and suppose $X$ proper.
The directions outside $X$ have pairwise nonproportional images
modulo $\lambda$. Write $G\bmod\lambda=g\lambda'$ with $g\ne0$
by primitivity. For each $y\notin X$ evaluate $G$ by a covector
taking values $1,0$ on $\lambda',y'$. It follows that
$\bar y^{b_y}\mid g$ modulo $\lambda$. These powers are coprime
and each has order zero along $X/k\lambda$. The remaining factor
of $g$ therefore has order at least $\nu_X(G)$. This gives
$\deg G\ge\nu_X(G)+\sum_{y\notin X}b_y$, contradicting \eqref{outside}.

Now choose $\lambda$ with $\cir_{\rho_\lambda}E\ne0$. Extend
$\lambda$ to a basis by choosing one further label from each
of a set of these planes independent modulo $\lambda$.
Some pairing of $E$ with $\rho_\lambda$ and $v-1$ other members
of the corresponding basis is a nonzero polynomial $f$. The
$v$-space spanned by the chosen labels contains at least
$1+2(v-1)$ directions, since the chosen planes intersect only
in $k\lambda$. Each such direction can replace a basis member
in the pairing, changing $f$ by a nonzero scalar. Thus every
corresponding $\tau$th power divides $f$, proving the estimate.
\end{proof}

Over the rational function field put
\[
 W(G)=\{w\in V'^*\otimes k(x): w(G)=0,\ w(\partial_i G)=0
                    \text{ for all }i\}.
\]
Multiplying $G$ by a nonzero rational function preserves $W(G)$
by the product rule. Membership in $\bigwedge^v W(G)$ means
that contraction by $G$ and by all its derivatives vanishes.

\begin{lemma}[Differential kernel]\label{contact}
Every nonzero homogeneous polynomial $\Omega\in\bigwedge^v W(G)$,
$v\ge1$, has degree at least $(2v-1)p$.
\end{lemma}
\begin{proof}
We induct on dimension, which must be at least $v+1$. At a label
$z$ use bases beginning with $z,z'$ and divide $G$ by its first
component, a unit at the prime $(z)$. The result is
$z'+z^\delta U$, with $\delta=\delta_z$ and $U$ regular at $(z)$
and taking values in the complementary coordinates. Contracting
with this vector and its derivatives gives
\begin{equation}\label{contacts}
 \cir_{z'}\Omega=-z^\delta\cir_U\Omega,\qquad
 \delta\cir_U\Omega=-z\cir_{\partial_z U}\Omega,\qquad
 \cir_{\partial_y U}\Omega=0\quad(y\ne z).
\end{equation}
If every $\delta_z$ is divisible by $p$, the first identity gives
$z^p\mid\cir_{z'}\Omega$ for all $z$. Lemma~\ref{tangency} applies.

Otherwise choose $z$ with $p\nmid\delta_z$. Remove the largest
common power of $z$ from $\Omega$ before applying \eqref{contacts}.
Its nonzero reduction modulo $z$ is an exterior vector on the dual
of $V'/kz'$ by the first identity. The other two identities put it
in $\bigwedge^v W(\bar U)$. Reduction commutes with the derivatives
in $y$, and $\bar U$ differs from the primitive vector in
Lemma~\ref{restrict} by a rational scalar. The degree has not
increased, so induction proves the claim.
\end{proof}

\subsection{The maximal minors}
We now return to $F$ and \eqref{eps}. Write $J_F$ for the matrix
with columns $\partial_i F$, and take ranks over $k(x)$. Set
\[
   \varkappa+1=\rk[F\mid J_F],\qquad s=\dim W(F)=m-\varkappa-1,
   \qquad K_0=\{v:J_Fv\in k(x)F\}.
\]
Then $\dim K_0=s+1$, since $J_F$ has rank $\varkappa$ modulo $F$.

\begin{proof}[Proof of Theorem~\ref{thm:log}]
For constant vectors $v_i$ in the variable directions form
\[
 \mathcal T(v_1,\ldots,v_\varkappa)=
 \frac{\prod_z z}{P_0^\varkappa}\,
 F\wedge J_Fv_1\wedge\cdots\wedge J_Fv_\varkappa .
\]
This tensor is nonzero and polynomial. Indeed, in bases beginning
with $z,z'$ every minor uses at least $\varkappa$ rows other
than the first. In these rows every entry is divisible by
$z^{b_z}$ except in the single column $\partial_z F$, where one
power may be lost. Thus each minor is divisible by
$z^{\varkappa b_z-1}$ when this exponent is positive. After the
normalization, entries omitting $\partial_z F$ remain divisible
by $z$. Counting degrees gives
\begin{equation}\label{minor}
 \deg\mathcal T=(\varkappa+1)(M-u)-\varkappa+a-\varkappa M
                    =(u+1)s+1-\eps.
\end{equation}

All values lie in the top exterior power of the column space,
and the alternating input factors through the $\varkappa$-space
modulo $K_0$. Both exterior powers are lines. Using fixed volume
forms to take complementary exterior coordinates, write
\[
 \mathcal T=(\star P_W)\otimes(\star\Theta),\qquad
 P_W\in\bigwedge^s W(F),\quad
 \Theta\in\bigwedge^{s+1}K_0 .
\]
To obtain polynomial factors, take a nonzero column of the tensor,
pass to complementary coordinates and divide by its gcd to form
$P_W$. The entries of $\Theta$ are then polynomial as well, since
a denominator would have to divide all entries of $P_W$.
Both factors are homogeneous. The divisibility for columns omitting
$\partial_z F$ now reads $z\mid\cir_z\Theta$, again by primitivity.

By Lemma~\ref{tangency}, $\deg\Theta\ge2s+1$, ruling out $s=0$
in \eqref{minor}. Lemma~\ref{contact} gives the remaining bound
\[
    (2s-1)p\le\deg P_W\le(u-1)s-\eps\le ps-1 .
\]
This is impossible for $s\ge1$ and proves the theorem.
\end{proof}

\section{Reaching the degree \texorpdfstring{$Q-r(t+1)$}{Q-r(t+1)}}\label{bounds}

\subsection{Choosing the first cost}
To use the vanishing theorem we need \eqref{eq:mix} on the
\emph{projected} list. The condition on individual weights in the
next corollary ensures this.

\begin{cor}[A criterion for degree $Q-u$]\label{combine}
With the parameters of Theorem~\ref{all}, let $r(t+1)\le u\le p+1$ be integral. Suppose
\begin{equation}\label{admit}
          (u+1)\chi_{r,c,L}(a)\ge R(ta+1)\qquad(1\le a<c).
\end{equation}
Then multiplication by $P_E^t$ is injective through degree $Q-u$ if
\begin{equation}\label{onethreshold}
             Q\ge Q_0,\qquad Q+u>Q_0+tK .
\end{equation}
\end{cor}
\begin{proof}
If $Q<u$ there is nothing to prove, so let $Q\ge u$. Suppose that injectivity fails in a
degree $d\le Q-u$, and apply Lemma~\ref{select}(i) with $\phi=\chi_{r,c,L}$.
Let $A$ be the resulting quotient and $d'$ its failure degree.

We first verify \eqref{eq:mix} for $A$ with $b_i=ta_i$, that is,
$tw_A(X)+\ell_A(X)<(u+1)\dim X$ for $X\ne0$. If $w_A(X)\le r\dim X$, then
$\ell_A(X)\le w_A(X)$ gives $tw_A(X)+\ell_A(X)\le r(t+1)\dim X\le u\dim X$. Otherwise
\eqref{budget} is strict. The labels in $X$ contribute $\sum_{z_i\in X}\chi(a_i)$ to
$\Xi_\chi(A;X)$, and \eqref{admit} gives
\[
    \frac{R}{u+1}\bigl(tw_A(X)+\ell_A(X)\bigr)\le\sum_{z_i\in X}\chi(a_i)
          \le\Xi_\chi(A;X)<R\dim X .
\]

In particular $b_i<u\le Q$. Theorem~\ref{thm:log} excludes
$H_1^0(A)_D$ for $D\le tN-u$. Lemma~\ref{account} and
Corollary~\ref{kerneldegree} now contradict failure.
\end{proof}

\begin{proof}[The last three-basis bound in Theorem~\ref{main:A}]
We apply Corollary~\ref{combine}. For three bases take $c=6$, $L=5/2$ and $u=5t+1$. Then
$u\ge3(t+1)$, the hypothesis $u\le p+1$ is $p\ge5t$, and the range $d\le Q-u$ is $d<Q-5t$.
The costs $\chi(a)$, $1\le a\le5$, are $5/2,4,11/2,6,15/2$. Substitution gives \eqref{admit}
for $R=15/2$ and $t\ge1$. Now $K=6$, $H=3/2$, and $\ssy=\floor{3t/2}$ because $p\ge5t$. Thus
\[
             Q_0=\tfrac{33}{2}t-\floor{3t/2}\le15t+\tfrac12 .
\]
For $Q\ge16t$ we have $Q\ge Q_0$ and
$Q+u\ge21t+1>Q_0+6t$, as required.
\end{proof}

\begin{lemma}[A uniform choice of parameters]\label{parameters}
For $u=r(t+1)$ take
\begin{equation}\label{firstpar}
          \theta=\logb(2r),\qquad c=2r,\qquad L=\frac{u+1}{2r+1}\,\theta .
\end{equation}
Then $L\ge L_{r,c}$ and \eqref{admit} holds. In particular $Q\ge 2rt(t+1)\theta$ suffices
for the range of Theorem~\ref{main:C} under its characteristic hypothesis.
\end{lemma}
\begin{proof}
We have $L\ge\theta$. Recall $f(a)=a\logb(a)/2$. For $r\ge3$,
$1+f(c)/(c-1)\le\theta$, and $f(a)/(a-1)$ increases for $a>1$. At $r=2$ check $a=2,3$
directly. On $2r\le a\le4r$ the bound $f(a)\le\theta(a-r)$ follows by convexity from the
two endpoints. This proves the cutoff inequalities.
Condition \eqref{admit} asks for
\[
                 L\ge\frac{(u+1)s_a}{(r+1)a-r}.
\]
With $f(a)$ in place of $s_a$ the right side increases up to $2r$, since
$(r+1)a-r-r\ln a>0$ for $a\ge1$. At $2r$ its value is $L$.
Finally $Q_0+tK=t(4K-H)-\ssy<4trL\le2rt(t+1)\theta$,
so both conditions of \eqref{onethreshold} hold at the stated threshold.
\end{proof}

\subsection{Proper extensions}
For $e\ge2$, the characteristic bound $p\ge u-1$ already supplies
the field size needed in Corollary~\ref{combine}. The following
calculation keeps the dependence on $t$ explicit.

\begin{proof}[Proof of Theorem~\ref{main:C}(i)]
Use the parameters of Lemma~\ref{parameters}. We have $Q\ge (u-1)^2$. Except for $t=1$ and $r=2,3$,
where Theorem~\ref{main:A} applies, $tK\ge u$. Indeed $L\ge2$ suffices for $t\ge2$, and $L\ge3$
for $t=1$, $r\ge4$. It is therefore enough to verify $Q+u>Q_0+tK$.

Put $\beta=(4r-5)\logb(2r)/(2r+1)$. Since $\ssy\ge t$,
\[
                  Q_0+tK\le t\bigl(4+\beta(u+1)\bigr).
\]
Subtracting the right side from $(u-1)^2+u$ gives
\[
             r(r-\beta)t^2+\bigl(2r^2-r-4-(r+1)\beta\bigr)t+r^2-r+1 .
\]
For $r\ge4$ we have $\beta\le r$. This follows from $2\logb(2r)\le r$ for $r\ge8$ and
$(2r)^{4r-5}\le 2^{r(2r+1)}$ for $4\le r\le7$. The middle coefficient is at least
$r^2-2r-4>0$. For $r=3$ use $\beta=\logb6<8/3$ to see that all three coefficients are positive. For $r=2$ the expression is
$8t(t-1)/5+3$.
\end{proof}

\subsection{Sharpness for two bases at arbitrary powers}
For $r=2$ the target in Theorem~\ref{main:C} is $Q-2t-2$. The following examples
show that one cannot increase this uniform degree, even when $t$
is not a Frobenius power. At $Q=p=2t+1$ the obstructed
degree is zero. Thus at this prime the power $t$ can already
give a vanishing product over an algebraically closed field.

\begin{prop}[Two-basis obstruction]\label{optimal}
Let $t\ge1$, $Q\ge2t+1$ and $n\ge2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Over an algebraically closed field there is a union $E$ of two bases such that
multiplication by $P_E^t$ is not injective in degree $Q-2t-1$.
\item If $p$ and $t$ are odd, the same holds over every field of characteristic $p$, with
$P_E=xy(x^2-y^2)$ in the plane.
\end{enumerate}
\end{prop}
\begin{proof}
It suffices to treat the plane, since one may adjoin the same further coordinates to both
bases. Let $D=Q-2t-1$. In $B_Q(V)$ the homogeneous part of degree $d$ has dimension $d+1$ for
$d<Q$ and $2Q-1-d$ for $Q\le d\le2Q-2$. Hence the source $B_Q(V)_D$ and the target
$B_Q(V)_{D+4t}$ of multiplication by the $t$th power of a product of four forms both have
dimension $Q-2t$.

(i) Consider $P=xy(x-y)(ax-by)$ for $[a:b]\in\mathbb P^1$. For every $[a:b]$ the four
factors can be paired into two bases. In the monomial bases the matrix of multiplication by
$P^t$ in degree $D$ is square of size $Q-2t$, and its entries are forms of degree $t$ in
$(a,b)$. Its determinant is zero or a binary form of degree $t(Q-2t)>0$. In either case it
vanishes at some point of $\mathbb P^1$ over an algebraically closed field.

(ii) Here $Q$ is odd, so that $D$ is even, and $x+y$, $x-y$ are independent. Every monomial
of $P_E^t=x^ty^t(x^2-y^2)^t$ has odd degree in $y$. Thus $P_E^t$ maps the span of the
$D/2+1$ monomials of degree $D$ with even degree in $y$ into the span of the monomials
$x^iy^j$ with $i+j=Q+2t-1$, $i,j<Q$ and $j$ odd. These are given by the odd $j$ with
$2t<j<Q-1$, and there are only $D/2$ of them.
\end{proof}

\section{Two successive projections}\label{double}
For $t=1$ the choice in \eqref{firstpar} gives
$K\sim r\logb r$, while Theorem~\ref{all} alone would allow
$K\sim\tfrac12 r\logb r$. Why does the logarithmic argument
increase this constant? The first cost has two jobs. It must give the logarithmic rank
condition \eqref{eq:mix}, and it must bound the loss when labels
become parallel. The first job forces the slope in \eqref{firstpar}
to be large. For the second we can use a smaller slope if we prescribe
the order of the reductions.

We choose a subspace $W$ using a second cost $\psi$. Whenever
possible, we prescribe a label outside the image of $W$. A contraction
through that label adds at least one dimension modulo $W$. We estimate
this dimension using $\psi$, reserving the original cost $\phi$ for
dimensions inside $W$. In the application to Theorem~\ref{main:C}
with $t=1$, this reduces the leading term of the coefficient of
$s$ from $r\logb r$ to $\tfrac12r\logb r$.

\subsection{The degree estimate}
Let $\phi$ be nonnegative and subadditive, let $c$ be a positive
integer and assume that for $x\ge y\ge1$ with $y<c$,
\begin{equation}\label{firstcost}
        \phi(y)\ge y+H,\qquad \phi(x)+\phi(y)-\phi(x+y)\ge y
\end{equation}
for some $H\ge1$. For the second cost take $\psi=\chi_{\rho,b,l}$, where
\[
            b\ge c,\qquad 2\le\rho<b,\qquad l\ge L_{\rho,b}.
\]
Put
\[
 T=\rho l,\quad h=l-1,\quad J=T-h,\quad d(k)=\psi(k)-k .
\]
Thus $d(k)\ge h$ for $1\le k<b$ by Lemma~\ref{merge}.
For a first cost bound $R>0$ assume
\begin{equation}\label{comparison}
       T\le R,\qquad \psi(a)\le(T/R)\phi(a)\quad(1\le a<c).
\end{equation}
A constant $\eta$ will measure the excess over the first bound
as we pass to shorter lists.

\begin{theorem}[Two projections]\label{two}
Let $A$ be simple with $a_i<c$, and suppose that for some $\eta\ge0$,
\begin{equation}\label{slack}
              \Xi_\phi(A;X)\le R\dim X+\eta \qquad(X\le V).
\end{equation}
Then
\begin{equation}\label{twoestimate}
 H_s^j(A)_D\ne0\quad\Longrightarrow\quad
 N-D/t\le \eta+Js+\mu j,\qquad\mu=R+J-2G-\gamma .
\end{equation}
We can always take $G=1$. If $j\le1$, we can take any
$1\le G\le\min(H,h)$ satisfying
\begin{equation}\label{groupcost}
 d(k)\ge h+(m-1)(G-1)\qquad(1\le m\le3,\quad m\le k<b).
\end{equation}
\end{theorem}

\begin{proof}
Induct on the number of labels. The empty list has $j=0$ and
$N-D/t\le0$. For a nonempty list write $V_0=\Span A$.
Observe that $J-h=(\rho-2)l+2\ge2$, so $J-G\ge2$.

\casehead{When the second cost suffices}
First suppose
\[
          \Xi_\psi(A;X)\le T\dim X+(T/R)\eta
                         \qquad(X\le V_0).
\]
The inequality extends to the ambient space by intersecting with $V_0$.
By Lemma~\ref{merge} it gives \eqref{budgetloss} with $K=J$,
$H$ there replaced by $h$, and excess $(T/R)\eta$.
Lemma~\ref{account} and the observation after its proof give
\[
       N-D/t\le (T/R)\eta+Js+(2J-h-\gamma)j .
\]
This suffices because $2J-h\le R+J-2G$.

\casehead{Choose $W$ when the second bound fails}
Otherwise some $X\le V_0$ violates the displayed cost bound.
Since \eqref{comparison} and \eqref{slack} give
$\Phi_\psi(A)\le T\dim V_0+(T/R)\eta$, subtraction yields
\[
          T\dim X+\Phi_\psi(\projlist_X A)<T\dim V_0 .
\]
Minimize $T\dim W+\Phi_\psi(\projlist_W A)$ over $W\le V_0$,
taking a minimizer of largest dimension. As in the proof of
Lemma~\ref{select}(ii), $W$ is proper and $B=\projlist_W A$ satisfies
$\Xi_\psi(B;U)<T\dim U$ for every nonzero $U\le V_0/W$.
A weight at least $b$ would violate this inequality on its line.
For each $U\le V_0/W$, Lemma~\ref{merge} bounds the loss
from merging labels by the cost of their mergers. Retaining the
full contribution of labels in $U$ gives
\begin{equation}\label{auxloss}
          \loss_B(U)\le T\dim U-\sum_{z\in B\cap U}d(a_z).
\end{equation}
Call the outside classes modulo $W$ the \emph{$W$-classes}.
The projected list $B$ determines the priorities and the bound
\eqref{auxloss}. All cohomological reductions act on $A$.

\casehead{Fix priorities before contracting}
First give priority to labels originally in $W$, ordered by
decreasing weight. Order the remaining classes modulo $W$ by
decreasing total weight, and within each class by decreasing
weight. Break ties once and for all. Call the original labels
in $W$ inside and the rest outside.

Let $Y$ be the span in $V$ of all labels contracted so far.
Keep a simple list by applying Lemma~\ref{free} to lower-priority
parallel labels after every move, as in Lemma~\ref{account}.
\par\noindent\textup{(a)} While a surviving label is outside $W+Y$, prescribe one such
label in Lemma~\ref{prescribe}. Any contraction there increases
$\dim((W+Y)/W)$, since the prescribed label belongs to the
contracted span. \par\noindent\textup{(b)} When all survivors lie in $W+Y$, use
Lemma~\ref{free} to remove all remaining outside labels. This
second step leaves $W+Y$ fixed.

We reach a nonzero group $H_{s'}^{j'}(A')_{D'}$ for a simple list
$A'$ of weight $N'$ consisting of images of inside labels. Since
$W$ is proper in $\Span A$, this list is shorter. From now on $Y$
is final. Write
\[
 U=Y\cap W,\qquad \ol Y=(W+Y)/W,\qquad
 v=\dim U,\qquad q=\dim\ol Y .
\]
Thus $\dim Y=q+v$. Denote the numbers of single contractions
in Lemmas~\ref{prescribe} and~\ref{free} by $n_1,n_2$, and the
number of circuit steps by $n_3$. We have
\begin{equation}\label{tworesources}
            s-s'=n_1,\qquad j-j'=n_2+\sum_F\Delta_F .
\end{equation}

\casehead{Identify the labels that contribute to the degree}
Among the labels of $B$ outside $\ol Y$, choose the highest-priority
one in each nonzero class modulo $\ol Y$. Call the corresponding
$W$-classes \emph{leading}. Form a sublist $A_*$ of the original
list by keeping the inside labels and \emph{all} members of the
leading classes. In passing from $A$ to $A_*$ we discard exactly
$\loss_B(\ol Y)$ units of weight.

Next let $C$ consist of the highest-priority representatives of
the nonzero classes of $A_*$ modulo $U$. These are heaviest
representatives, since $U\le W$ and separate $W$-classes cannot
merge modulo $U$. Write $\omega=\loss_{A_*}(U)$. The two successive
choices give
\[
                       N=N_C+\omega+\loss_B(\ol Y).
\]
We claim that the inside members of $C$ give precisely $A'$,
and every outside member of $C$ is deleted with its full degree
shift.

For inside labels, proportionality modulo $Y$ is equivalent to
proportionality modulo $U$. No inside representative is prescribed
in (a) or removed in (b). Nor can it be lost in a simplification,
since a higher-priority competitor would be inside and in the same
class modulo $U$. Simplicity at the end proves the inside assertion.

An outside representative $z$ of $C$ lies outside the final $W+Y$.
It must therefore disappear during (a), and cannot be contracted.
If a simplification removed it, some label $y$ of higher priority
would satisfy $y\equiv\epsilon z\bmod Y$ with $\epsilon\ne0$.
Then $y$ is outside and its $W$-class agrees with that of $z$
modulo $\ol Y$ as a direction. By the leading choice it must belong
to the same $W$-class. Normalize the two labels to agree modulo $W$.
Reduction modulo $W+Y$ now forces $\epsilon=1$, so $y-z\in U$.
This contradicts the choice of $z$ in $C$, proving the claim.

The full degree shifts total at least $t(N_C-N')$, in addition to
the circuit contributions $\sum_F\delta_F$. Substituting for $N$ gives
\begin{equation}\label{pass}
 N-D/t\le N'-D'/t+\omega+\loss_B(\ol Y)-\sum_F\delta_F/t .
\end{equation}

\casehead{Pass the first cost bound to $A'$}
Mark each contracted single and all members of each contracted
circuit. The marked labels span $Y$. Of the $M$ marks let $i$ be
inside, necessarily in $U$. Group the rest by their directions
modulo $W$, with group sizes $m_\nu$ and full $W$-class weights
$k_\nu\ge m_\nu$ for $1\le\nu\le g$. The marked directions span
$\ol Y$, so none is leading and $g\ge q$. Thus
\begin{equation}\label{marked}
 M=q+v+n_3=i+g+e_0,\qquad e_0=\sum_{\nu=1}^g(m_\nu-1).
\end{equation}
Indeed, each contracted circuit marks one more label than its rank.

For $Z\le V/Y$ take $X$ to be the inverse image of $Z$ under
$W\to V/Y$. Then $U\le X\le W$ and $\dim X\le v+\dim Z$.
We show that
\begin{equation}\label{inside}
        \Xi_\phi(A;X)\ge\Xi_\phi(A';Z)+\omega+iH+e_0 .
\end{equation}
Apply Lemma~\ref{rep} to $A_*$ with $U\le X$. This gives
\[
        \Xi_\phi(A_*;X)\ge\Xi_\phi(C;X)+\omega+H\ell_{A_*}(U).
\]
The inside members of $C$ contribute $\Xi_\phi(A';Z)$ by the
definition of $X$. Each marked inside label is counted in
$\ell_{A_*}(U)$. To restore the other marks, take one marked
$W$-class at a time. Its marked members are proportional modulo
$U$ because they belong to $Y$ and are proportional modulo $W$.
They therefore merge modulo $X$, at a cost of at least one per
member after the first by \eqref{firstcost}. The remaining labels
cannot decrease the cost drop. This proves \eqref{inside}.

Combining \eqref{slack} and \eqref{inside} gives
\begin{equation}\label{excessnew}
        \Xi_\phi(A';Z)\le R\dim Z+\eta',\qquad
        \eta'=\eta+Rv-\omega-iH-e_0 .
\end{equation}
Taking $Z=0$ shows $\eta'\ge0$. Hence induction bounds
$N'-D'/t$ by $\eta'+Js'+\mu j'$ since $j'\le j$.

\casehead{Sum over contractions}
Each single from Lemma~\ref{prescribe} and each circuit raises $q$
by at least one. Thus $q\ge n_1+n_3$, while $q+v=n_1+n_2+\sum_F v_F$.
If $j\le1$, \eqref{tworesources} gives
$v+n_3\le n_2+\sum_F v_F\le2$ since $v_F\le\Delta_F+1$.
Consequently $m_\nu\le M-g+1\le3$.
We may therefore use \eqref{groupcost} for each marked class.
For general $j$ and $G=1$, the inequality holds for all group
sizes by $d(k)\ge h$. In both cases
\[
 iH+e_0+\sum_{\nu=1}^g d(k_\nu)
 \ge iH+gh+Ge_0\ge qh+G(M-q).
\]
Use \eqref{auxloss} with $U=\ol Y$ and insert the induction bound
in \eqref{pass}. The two occurrences of $\omega$ cancel, leaving
\[
 N-D/t\le\eta+Js'+\mu j'+Jq+(R-G)v-Gn_3-\sum_F\delta_F/t .
\]
A single in Lemma~\ref{prescribe} costs $J$. One in
Lemma~\ref{free} costs at most $R-G\le\mu$, since $\gamma\le2$.
As $J\le R-G$, the contribution of each circuit is at most
\[
       (R-G)(v_F-1)+(J-G)-\delta_F/t\le\mu\Delta_F
\]
by Lemma~\ref{charge} with $B=R-G$ and $a=J-G$.
Summation using \eqref{tworesources} proves \eqref{twoestimate}.
\end{proof}

\subsection{The numerical consequence}

\begin{cor}[Degree $Q-u$ with two projections]\label{tworesult}
Assume the hypotheses of Theorem~\ref{two}, with $\eta=0$,
$b_i\le Q$ and $1\le u\le Q$. Suppose $H_1^0(A)_D=0$
for $D\le tN-u$. Write $R_1=R-1$ and $T_1=J$.
Then multiplication by $P_A^t$ is injective through degree $Q-u$ if
\begin{equation}\label{threshold}
    Q\ge t(R_1+2T_1-1)-\ssy,\qquad
    Q+u>t(R_1+3T_1-1)-\ssy .
\end{equation}

Alternatively, put $K=R-H$ and suppose $K-H\ge2$,
$tK,tJ\ge u$. Choose $G$ as in \eqref{groupcost} with
$1\le G\le\min(H,h)$. It suffices that $Q>\max(P_2,P_3)$, where
\begin{align}
 P_2&=t(R+3J-2G)-\ssy-u,\label{secondrow}\\
 P_3&=\min\left\{t(R+2J-2)-\ssy+\frac{tJ-u}{2},\
                 t(3K-H)-\ssy+\frac{tK-u}{2}\right\}.
                 \label{laterrows}
\end{align}
\end{cor}
\begin{proof}
For \eqref{threshold}, apply Corollary~\ref{kerneldegree} with
$K=T_1$ and $\lambda=R+J-2-\gamma$.
For the alternative, a failure gives a group as in
Lemma~\ref{detect} with $s=j+1$ and $tN-D\ge jQ+u$.
The first-row vanishing forces $j\ge1$. For $j=1$,
\eqref{twoestimate} gives $Q\le P_2$. For $j\ge2$, use
\eqref{twoestimate} with $G=1$ and also Lemma~\ref{account},
which applies by Lemma~\ref{rep}. Dividing by $j$ gives the
two upper bounds in \eqref{laterrows} with denominator $j$
in place of $2$. Both numerators are nonnegative.
\end{proof}

For $\phi=\chi_{r,c,L}$ and $R=rL$ take
\begin{equation}\label{rho}
       \rho=r,\qquad b\ge c,\qquad L_{r,b}\le l\le L .
\end{equation}
Then $H=L-1$, $h=l-1$, $J=(r-1)l+1$ and $K=(r-1)L+1$.
Indeed Lemma~\ref{merge} gives \eqref{firstcost}, and
\[
 \psi(a)=la-s_a\le la-(l/L)s_a=(T/R)\phi(a)\qquad(1\le a<c).
\]
If \eqref{admit} holds and $r(t+1)\le u\le\min(p+1,Q)$,
apply Lemma~\ref{select}(i) to a hypothetical failure.
The proof of Corollary~\ref{combine} excludes the first row
on the selected list, so Corollary~\ref{tworesult} applies.

\subsection{Finite parameters}\label{finiteexamples}
For example, with $t=1$, $r=7$, $u=c=14$, $L=25/7$, $b=18$,
$l=16/5$ and $G=3/2$ one gets $P_2=338/5$ and $P_3=131/2$.
Thus $p=71$ gives degree $57$ in all dimensions.
More generally, with $t=1$ and $u=c=2r$, each row below gives
degree $p-2r$ for all primes $p\ge p_0$.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$r$&$L$&$b$&$l$&$G$&$\floor{P_2}$&$\floor{P_3}$&$p_0$\\
\midrule
6&10/3&13&16/5&11/5&53&52&59\\
7&25/7&18&16/5&3/2&67&65&71\\
8&4&20&10/3&7/3&83&81&89\\
9&608/151&22&80/23&57/23&98&96&101\\
10&336/83&25&40/11&29/11&115&111&127\\
11&45/11&33&81/22&113/44&130&125&131\\
12&13/3&36&48/13&35/13&146&141&149\\
13&57/13&37&64/17&47/17&163&156&167\\
14&32/7&41&96/25&71/25&182&174&191\\
15&71/15&42&192/49&143/49&201&192&211\\
16&5&43&4&3&224&213&227\\
\bottomrule
\end{tabular}
\end{center}
Use \eqref{binary} up to $s_{84}$ in \eqref{cut} for both slopes.
For \eqref{admit} check $((r+1)a-r)L\ge(2r+1)s_a$ for $1\le a<2r$.
For \eqref{groupcost} compare $(l-1)(k-1)-s_k$ with
$(\min(k,3)-1)(G-1)$ for $1\le k<b$. These inequalities hold
in every row, with $1\le G\le h$ and $K\ge J\ge2r$.
The floors in the last two tests use $\sigma_p(1)=1$.
In particular, equality at $P_2=163$ in the row $r=13$
does not suffice for the strict test.

\subsection{A bound for large numbers of bases}

\begin{theorem}[Explicit threshold for many bases]\label{finite}
Let $E$ have density at most $r\ge64$, $u=r(t+1)$ and $p\ge u-1$. Use \eqref{firstpar},
put $R=rL$, $\rho=r$, $R_1=R-1$ and $T_1=(r-1)l+1$, and take
\[
              b=\ceil{r\theta},\qquad l=1+\frac{b\logb b}{2(b-1)} .
\]
Then multiplication by $P_E^t$ is injective through degree $Q-u$ if
\begin{equation}\label{sufficient}
                     Q>t(R_1+3T_1-1)-\floor{3t/2}-u .
\end{equation}
\end{theorem}
\begin{proof}
We verify \eqref{rho} for $\phi=\chi_{r,c,L}$ with the parameters \eqref{firstpar}. By
Lemma~\ref{parameters}, $L\ge L_{r,c}$ and \eqref{admit} holds. Recall that
$f(a)=a\logb(a)/2$, so that $l=1+f(b)/(b-1)$.

\casehead{The slope $l$}
Since $r\ge64$ we have $\theta\ge7$ and $b\ge r\theta\ge448$. Also $b\le2r\theta$, so
$\logb b\le\theta+\logb\theta$. As $b/(b-1)\le448/447$,
\[
                 l\le1+\frac{224}{447}(\theta+\logb\theta)\le\theta-1\le L-1.
\]
The middle inequality holds at $\theta=7$, where its left side is less than $5.92$, and the
difference of its two sides increases with $\theta$. The last inequality holds because
$L=(u+1)\theta/(2r+1)\ge\theta$. Consequently
$\rho l=rl\le r\theta\le b$. In particular $\rho<b$ and $b\ge2r=c$.

\casehead{The cutoff for $\psi$}
We show that $l\ge L_{\rho,b}$, in the notation \eqref{cut}. First, $l\ge2$. For $2\le a<b$ we
have $s_a\le f(a)$, and $f(a)/(a-1)$ increases, so that $1+s_a/(a-1)\le l$. For
$b\le a\le2b-2$ we need $s_a\le l(a-\rho)$. Since $f$ is convex and the right side is linear
in $a$, it suffices to verify $f(a)\le l(a-\rho)$ at $a=b$ and at $a=2b$. There
\[
        l(b-\rho)\ge(l-1)b\ge f(b),\qquad
        l(2b-\rho)\ge2(l-1)b+b\ge2f(b)+b=f(2b),
\]
by $\rho l\le b$ and $(l-1)b=f(b)\,b/(b-1)$. This argument used only that
$l=1+f(b)/(b-1)\ge2$ and $\rho l\le b$. It will be used again in Section~\ref{mixed}.

\casehead{Conclusion}
Thus \eqref{rho} holds, and Corollary~\ref{tworesult} applies. Since
$p\ge u-1\ge\floor{3t/2}$, Corollary~\ref{strings} gives $\ssy=\floor{3t/2}$, and
\eqref{sufficient} is the second inequality in \eqref{threshold}. It implies the first if
$tT_1\ge u$. Now $l=1+b\logb b/(2(b-1))>3$ gives $T_1>3r-2$, and
$t(3r-2)\ge r(t+1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:C}(ii)]
Let $t$ be fixed and $r\to\infty$. In Theorem~\ref{finite} we have
$L=(\frac{t+1}2+o(1))\theta$ and $\theta=(1+o(1))\logb r$, so that
$R=(\frac{t+1}{2}+o(1))r\logb r$. Moreover $\rho=r$ and
$l=(\frac12+o(1))\logb b=(\frac12+o(1))\logb r$, so that
$T_1=(\frac12+o(1))r\logb r$. Thus
\[
     \frac{R_1+3T_1-1}{r\logb r}=
        \frac{t+1}{2}+\frac32+o(1)=\frac{t+4}{2}+o(1).
\]
The terms $\floor{3t/2}+u$ in \eqref{sufficient} are lower order.
This proves part (ii), with any strict inequality absorbed by
rounding the sufficient threshold up to the next integer.
\end{proof}

\section{When several factors have the same direction}\label{mixed}
For $X\le V$, let $w(X)$ count the occurrences of forms of $E$
in $X$ and $\ell(X)$ their distinct directions. The first-row
test \eqref{eq:mix} counts a direction with multiplicity $a$
at cost $a+1$. We can preserve this more precise information
through the quotient selection.

\begin{mainthm}\label{main:E}
\resultmark{Theorem E. Multiplicities and directions}
Suppose $p\ge r$ and
\[
                  w(X)+\ell(X)<(r+2)\dim X\qquad (0\ne X\le V).
\]
Then multiplication by $P_E$ is injective through degree $Q-r-1$ if
\[
                 Q\ge (4r-2)\floor{(r+1)/2}+3-r .
\]
The same conclusion holds if $e\ge3$, or if $e\ge2$ and $p\ge\min\{2r-1,17\}$.
\end{mainthm}

For a list of density at most $r$, the additional condition
$\ell(X)<2\dim X$ for $X\ne0$ suffices for the rank inequality.

\begin{theorem}[A mixed rank condition]\label{mix}
Let $u\ge3$ be an integer and $p\ge u-1$. Let $P=\prod_iz_i^{b_i}$ with pairwise nonproportional $z_i$,
and suppose \eqref{eq:mix} holds. Put $C=\floor{u/2}$ and $R=C(u+1)$. Multiplication by $P$
is injective through degree $Q-u$ if
\begin{equation}\label{mixedone}
                         Q\ge(4u-6)C+4-u .
\end{equation}
For $u\ge64$ another sufficient bound is
\begin{equation}\label{mixedtwo}
        Q>R+3\big((\rho-1)l+1\big)-u-3,\qquad
        \rho=\frac R{C-1},\quad b=\ceil{u\logb(2u)},\quad
        l=1+\frac{b\logb b}{2(b-1)} .
\end{equation}
The right side in \eqref{mixedtwo} is
$\tfrac12u^2+(\tfrac32+o(1))u\logb u$.
\end{theorem}
\begin{proof}
If $Q<u$ there is nothing to prove. Let $\phi(a)=C\min(a+1,u+1)$, so that $\phi(a)=R$ for
$a\ge u$.

\casehead{Properties of the cost}
Let $x\ge y\ge1$ with $y<u$. We claim that the merger of $x$ and $y$ costs at least $y$. If
$x\ge u$, the cost $\phi(x)+\phi(y)-\phi(x+y)$ is $\phi(y)=C(y+1)$. If $x<u$, it equals
$C\max(1,x+y-u+1)$. This is at least $y$ when $y\le C$. When $y>C$ we have
$x+y-u+1\ge2y-2C$, because $u\le2C+1$, and $2C(y-C)\ge y$, because
$(2C-1)y\ge(2C-1)(C+1)\ge2C^2$. For two arguments at least $u$ the cost is $R$. Hence
$\phi$ is subadditive. Moreover, for $a<u$,
\[
           \phi(a)=a+H+(C-1)(a-1)\ge a+H,\qquad H=2C-1 .
\]

Thus \eqref{firstcost} holds with $c=u$. By Lemma~\ref{rep},
for any simple list $A$ with weights below $u$,
\begin{equation}\label{mixloss}
             \Xi_\phi(A;X)\ge\loss_A(X)+H\ell_A(X).
\end{equation}

\casehead{Select a quotient}
Suppose injectivity fails in degree $d\le Q-u$. Condition
\eqref{eq:mix} passes to restrictions. Applied on a line it gives
$b_i<u$, and applied to the ambient space it gives
$\Phi_\phi(E)=C\sum_i(b_i+1)<R\dim V$ for any nonempty such list $E$.
Lemma~\ref{select}(ii) therefore gives a failure in degree $d'\le d$
on a simple list $A$ with all weights $a_i<u\le Q$ and
\begin{equation}\label{mixstrict}
             \Xi_\phi(A;X)<R\dim X\qquad(0\ne X\le V).
\end{equation}
The labels in $X$ alone contribute
$C\sum_{z_i\in X}(a_i+1)$, so $A$ still satisfies \eqref{eq:mix}.
Hence Lemma~\ref{detect} and Theorem~\ref{thm:log} give a nonzero
class in a row $s\ge2$.

\casehead{The first bound}
Put $K=R-H=(u-1)C+1$. Then $K-H=(u-3)C+2\ge2$ and $K\ge u$. By \eqref{mixloss} and
\eqref{mixstrict}, the inequality \eqref{budgetloss} holds, strictly for $Y\ne0$.
Lemma~\ref{account}, with $\lambda=2K-H-1$, gives a strict inequality in \eqref{balance} for
$j=s-1>0$. All the quantities are integers, so that
\[
      sQ-d'\le Ks+(2K-H-1)(s-1)-1,\qquad\text{that is,}\qquad
      d'\ge Q-K+1+(s-1)(Q-3K+H+1).
\]
Condition \eqref{mixedone} is $Q\ge4K-H-1-u$. Since $K\ge u$, it makes the coefficient of
$s-1$ nonnegative, and for $s\ge2$ it gives $d'\ge2Q-4K+H+2\ge Q-u+1$. This contradicts
$d'\le Q-u$.

\casehead{The second bound}
Let $u\ge64$. We apply Corollary~\ref{tworesult} with $c=u$, the cost $\phi$, the constant
$R$, and $\psi=\chi_{\rho,b,l}$ with the parameters of \eqref{mixedtwo}. We have
$T/R=l/(C-1)$ and $\phi(a)-a\ge(C-1)a$ for $a<u$, so the comparison in \eqref{comparison}
follows from $\psi(a)\le la$. Put $\theta=\logb(2u)\ge7$. As $C\ge(u-1)/2$,
\[
     \frac\rho u=\frac{C(u+1)}{(C-1)u}\le\frac{u^2-1}{u(u-3)}\le1+\frac3{u-3}
            \le1+\frac1{\theta-1},
\]
the last because $3\theta\le u$ for $u\ge64$. The estimate of $l$ in the proof of
Theorem~\ref{finite}, with $u$ in place of $r$, gives $l\le\theta-1$, and $\theta\le C$.
Hence $l\le C-1$ and $\rho l\le u\theta\le b$. By the same proof, $l\ge L_{\rho,b}$. Also
$b\ge u=c$ and $2\le\rho<b$. Now $T=Rl/(C-1)\le R$, so that $T_1\le R_1$ because $l\ge2$,
and $T_1=(\rho-1)l+1\ge u$ because $\rho>u+1$. With $t=1$ and $\sigma_p(1)=1$ the second
inequality in \eqref{threshold} is \eqref{mixedtwo}, and it implies the first since
$T_1\ge u$. By \eqref{mixstrict} the list $A$ satisfies \eqref{slack} with $\eta=0$, and
Corollary~\ref{tworesult} gives a contradiction.

Finally $R=\tfrac12u^2+O(u)$, $\rho=(1+o(1))u$ and $l=(\frac12+o(1))\logb u$. This gives the last
assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:E}]
\casehead{The extension-degree conditions}
Take $u=r+1$ in Theorem~\ref{mix}. Its hypotheses are those of Theorem~\ref{main:E}, and
\eqref{mixedone} is the stated bound on $Q$. Since $C\le(r+1)/2$, the right side of
\eqref{mixedone} is at most $(2r-1)(r+1)+3-r=2r^2+2$. For $r\ge3$ this is at most $r^3$ and
at most $(2r-1)^2$, and at $r=2$ the bound is $7$, which is less than $2^3$ and $3^2$. As
$p\ge r$, this proves the assertion for
$e\ge3$, and for $e\ge2$ and $p\ge2r-1$. It remains to treat $e\ge2$ and $p\ge17$. Then
$Q\ge\max(289,r^2)$, and we show that this suffices.

For $r\le11$ we have $2r^2+2\le244$. For $r\ge63$, that is, $u\ge64$, we use
\eqref{mixedtwo}. There $\rho\le u+4$, because $C-1\ge(u-3)/2$ gives $(u+1)/(C-1)\le3$, and
$l\le\theta-1=\logb u$. With $R\le u(u+1)/2$ the right side of \eqref{mixedtwo} is at most
\[
               (u^2-u)/2+3(u+3)\logb u < (u-1)^2=r^2,
\]
where we used $\logb u\le u/10$ for $u\ge64$.

\casehead{The finite range}
For $12\le r\le62$ we apply Corollary~\ref{tworesult} as in the second part of the proof of
Theorem~\ref{mix}, with other parameters. Fix $b$ and $l$, and with $C$, $R$ as in
Theorem~\ref{mix} put
\[
        T=\max\left\{2l,\max_{1\le a<u}
                \frac{R(la-s_a)}{(C-1)a+C}\right\},\qquad
        \rho=T/l,\qquad T_1=T-l+1.
\]
Since $\phi(a)-a=(C-1)a+C$, the second maximum makes the comparison in \eqref{comparison}
hold at every weight, and $T\ge2l$ gives $\rho\ge2$. Its term $a=1$ gives
$T\ge Rl/(2C-1)>(u+1)l/2$, hence $T_1\ge u$ for $l\ge2$. Therefore the first inequality in
\eqref{threshold} follows from the second. To state the remaining conditions put
\[
 H_b=\max_{2\le a<b}\left(1+\frac{s_a}{a-1}\right),\quad
 M_b=\min_{b\le a\le2b-2}(la-s_a),\quad
 G=\max(289,r^2)-R-3T_1+u+3 .
\]
By \eqref{cut}, the cutoff condition $l\ge L_{\rho,b}$ means that $l\ge2$, $H_b\le l$ and
$T\le M_b$. The second inequality in \eqref{threshold} holds for every
$Q\ge\max(289,r^2)$ exactly when $G>0$. Thus it suffices that
\[
     b\ge u,\qquad H_b\le l,\qquad T\le M_b<lb,\qquad T\le R,\qquad G>0 .
\]
Here $M_b<lb$ gives $\rho<b$, and $T\le R$ gives $T_1\le R_1$. The following table lists, for
three ranges of $r$, a choice of $b$ and $l$, the resulting values of $H_b$ and $M_b$, and the
largest $T$ and the smallest $G$ that occur in the range.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$r$&$b$&$l$&$H_b$&$M_b$&$\max T$&$\min G$\\
\midrule
$12$--$17$&37&$15/4$&$111/31$&$48$&$9405/196$&$323/98$\\
$18$--$25$&66&$33/8$&$85/21$&$309/4$&$43875/584$&$1247/392$\\
$26$--$62$&180&$21/4$&$813/178$&$304$&$42160/181$&$10767/292$\\
\bottomrule
\end{tabular}
\end{center}
In particular $\max T\le M_b$ and $\min G>0$ in each row.
For $T\le R$, use $M_b\le C(u+1)$ at the left endpoint of
each range and monotonicity of $C(u+1)$. The entries use \eqref{binary}
through $s_{358}$.
\end{proof}

\section{From a small multiplier to a top coefficient}\label{tracesec}
We turn to Theorem~\ref{main:B}. For a prescribed small degree
one can trade one degree of the multiplier for one more copy of
each distinct direction in the product. This operation explains
the sum $t+d$ in the theorem. It also gives the extension-field
result in Section~\ref{digits}.

\subsection{A substitution that preserves all the factors}
Write $\partial^{[\alpha]}f$ for the coefficient of $Z^\alpha$
in $f(x+Z)$, the Hasse derivative of multi-index $\alpha$.
For $|\alpha|<Q$ this descends to $B_Q$ since
$(x_i+Z_i)^Q=x_i^Q+Z_i^Q$.

\begin{lemma}[Changing the multiplier]\label{differentiate}
Let $G$ be a product of linear forms, and let $R_0$ be a nonzero
polynomial divisible by every distinct factor. In $B_Q(V)$,
\begin{equation}\label{hasse}
 Gf=0\quad\Longrightarrow\quad
 G R_0^{|\alpha|}\partial^{[\alpha]}f=0\qquad(|\alpha|<Q).
\end{equation}
Consequently if $1\le d<Q$ and $G$ has a nonzero homogeneous
annihilator of positive degree at most $d$, there is a power
$h=p^a\le d$, allowing $h=1$, such that
\begin{equation}\label{powerkernel}
 G R_0^{d-h} L=0,\qquad 0\ne L\in\Span_k\{x_1^h,\ldots,x_n^h\}.
\end{equation}
In particular when $d<p$ one need only test linear forms against
$GR_0^{d-1}$ and check that this product is nonzero.
\end{lemma}
\begin{proof}
Work in $B_Q(V)[Z]/(Z_1,\ldots,Z_n)^Q$. Substitute
$x\mapsto x+R_0(x)Z$, which preserves the relations $x_i^Q=0$.
For every factor $z$ we have
\[
 z(x+R_0 Z)=z(x)\bigl(1+(R_0/z)(x)z(Z)\bigr).
\]
The parenthesis is a unit, since its constant term in $Z$ is one.
Cancel all these units. The transformed equation becomes
$G(x)f(x+R_0 Z)=0$, giving \eqref{hasse} coefficient by coefficient.

Take a nonzero homogeneous annihilator $f$ of degree $1\le j\le d$.
Let $h$ be the largest power of $p$ dividing every exponent of every
monomial of $f$, and write $f=g(x^h)$. Some monomial $x^\nu$ of $g$
has $\nu_i$ prime to $p$ for some $i$. For $\alpha=h(\nu-\mathbf e_i)$,
the identity $(x+Z)^h=x^h+Z^h$ in each coordinate gives
\[
 \partial^{[\alpha]} f=(\partial^{[\nu-\mathbf e_i]}g)(x^h)=L.
\]
This is a linear combination of $h$th powers of the coordinates.
The coefficient of $x_i^h$ is $\nu_i$ times the chosen coefficient,
hence nonzero. Now $|\alpha|=j-h$. Multiply \eqref{hasse} by
$R_0^{d-j}$ to get \eqref{powerkernel}.
\end{proof}

For $d<p$, taking $G=P^t$ and $R_0=P$ leaves us with $P^{t+d-1}\ell$.
The linear factor $\ell$ is arbitrary. To allow this extra factor
we need a little flexibility in the rank bound.

\subsection{The relation space}
In Sections~\ref{tracesec}--\ref{linear}, $D$ denotes a list and
the exterior derivative is written $\dd$. The weights in these sections
are independent of the costs used for projections.
Let $D=(d_i)_{i\in I}$ be a list of \emph{nonzero} linear forms.
The dual list $E=(z_i)_{i\in I}$ may contain zeros. In fact $z_i=0$
exactly when $d_i$ is outside the span of the other forms. More precisely, let $R$ be the kernel of
$k^I\to V$ sending the $i$th coordinate vector to $d_i$, put
$W=R^*$, and let $z_i$ be the $i$th coordinate function on $R$.
For $m=\dim W$ define $\tau_W$ on forms of degree $(p-1)m$ by
\[
              \tau_W(g)=[Y_1^{p-1}\cdots Y_m^{p-1}]g .
\]
This is the top coefficient in $B_p(W)$ and changes by a nonzero
scalar under a basis change. It kills derivatives in this degree,
since producing exponent $p-1$ by differentiation costs a factor $p$.

For $1\le s_i\le p$, give label $i$ primal exponent $s_i-1$ and dual capacity
$b_i=p-s_i$. We also assign a real weight $a_i$ with $s_i\le a_i\le p$.
Use $s(T),b(T),a(T)$ for sums over sets of indices. Define
\begin{equation}\label{deficiency}
 \Delta_W(E)=\max_{J\le W}\left(p\codim_W J-
                 \sum_{z_i\notin J}(p-a_i)\right).
\end{equation}
We omit the subscript $W$ when the ambient space is clear.
Zero labels do not affect this maximum.

\begin{lemma}[Coefficient test]\label{traceequiv}
For $0\le e_i<p$ one has
\[
 \prod_i d_i^{e_i}\ne0\ \text{in }B_p(V)
 \quad\Longleftrightarrow\quad
 \tau_W\left(\prod_i z_i^{u_i}\right)\ne0
 \quad\text{for some }0\le u_i\le p-1-e_i,\quad \sum_i u_i=(p-1)m .
\]
A zero dual label must have $u_i=0$. For real weights $0\le a_i\le p$,
\begin{equation}\label{dualdef}
 \Delta_W(E)= \delta_a(D):=
            \max_{T\subseteq I}\bigl(a(T)-p\rk D_T\bigr),
\end{equation}
where $D_T$ is the sublist on $T$ and zero dual labels can be omitted.
\end{lemma}
\begin{proof}
Take a matrix $A$ whose rows form a basis of $R$, so its columns
represent the $z_i$. In $k[T_i:i\in I]/(T_i^p:i\in I)$ put
$\sigma=\prod_{\nu=1}^m(\sum_i A_{\nu i}T_i)^{p-1}$. Extending the
row forms to a basis shows that the annihilator of $\sigma$ is their
ideal, precisely the kernel of substitution $T_i\mapsto d_i$. Here
one may replace $V$ by the span of $D$ by extending a basis.
For $|u|=(p-1)m$ with each $u_i<p$, multinomial expansion gives
\[
 [T^u]\sigma=\frac{((p-1)!)^m}{\prod_i u_i!}\,
                \tau_W\left(\prod_i z_i^{u_i}\right).
\]
Both sides sum over arrays with row sums $p-1$ and column sums $u_i$.
Multiplication by $T^e$ keeps exactly the terms satisfying the stated
bounds. Finally, for $J\le W$ put $T=\{i:z_i\notin J\}$. The vectors
of $J^\perp\le R$ are supported on $T$. Thus $\codim_W J\le|T|-\rk D_T$,
so the left side of \eqref{dualdef} is at most the right.
Conversely, for any $T$ take $J=\Span\{z_i:i\notin T\}$. Its
annihilator consists of \emph{all} relations supported on $T$,
hence has dimension $|T|-\rk D_T$. The penalty in
\eqref{deficiency} is at most $\sum_{i\in T}(p-a_i)$. This proves
the reverse inequality.
\end{proof}

\casehead{How one extra copy can change a coefficient}
Take $p$ copies of the same form $X$, with $p$ odd. The relation
space is the hyperplane $\sum_i t_i=0$, so the dual labels are
$Y_1,\ldots,Y_{p-1}$ and $x=-\sum_i Y_i$. With primal exponents
one, the capacities sum to $p(p-2)$, one short of the top degree
$(p-1)^2$. Relaxing just the capacity of $x$ by one gives
\[
 \tau_W\left(x^{p-1}\prod_{i=1}^{p-1}Y_i^{p-2}\right)
          =(-1)^{p-1}(p-1)!\ne0 .
\]
All the ordinary copies are used. In general some may be left
over, and their span determines where we should work.

\subsection{Why a differential complex appears}
Consider a product that vanishes, but survives after deletion of
any one label. The coefficient test supplies a nonzero top coefficient
if we relax one capacity. To keep that coefficient nonzero while
differentiating, we will need to know which unused copies still
span. This leads to the following spaces of \emph{ordinary}
polynomials.

For a multiset $M$ of nonzero vectors in $W$ put
\[
 \cP_d(M)=\Span_k\left\{\prod_{z\in A}z:
 A\subseteq M,\quad |A|=d,\quad \Span(M\del A)=W\right\}
 \subseteq \Sym^d W .
\]
Here $A$ selects occurrences. This is the central space of zonotopal
algebra \cite{HR}. Following Wang and Yang \cite{WaY}, give variables
and differentials weight one and put
\begin{equation}\label{centralcomplex}
 \cC^j(M,w)=\cP_{w-j}(M)\otimes\bigwedge^j W,\qquad
 \dd f=\sum_\nu\partial_\nu f\,\dd Y_\nu
\end{equation}
in any basis $(Y_\nu)$ of $W$, with the usual exterior derivative
on forms. Negative degrees give zero. Differentiating a generating product
frees an occurrence, so $\dd$ preserves the indicated spaces. Write
$H^j(M,w)$ for this cohomology. For $x\ne0$ the relative complex
$\cC_x$ projects exterior factors modulo $\dd x$ but retains all scalar
variables. Write $\dd_x$ for its differential and $H_x^j(M,w)$
for its cohomology. Once a complement to $kx$ is chosen, we use it
to write relative forms with no exterior factor $\dd x$.

For a list $E$ of nonzero labels write $M_E=\sum_i b_i[z_i]$,
where brackets indicate copies. In degree $\dim W$, a functional
that is nonzero on the central space and kills derivatives detects
a nonzero cohomology class. We will use one elementary restriction
rule, proved in Lemma~\ref{eulerres} below. If $H^q(M_E,w)\ne0$
and $p\nmid w$, some hyperplane $K$ has
\[
 H^{q-1}(M_{E\cap K},w-b(T))\ne0,
       \qquad T=\{i:z_i\notin K\}.
\]
Thus a top class stays in top degree under the restriction.

\begin{lemma}[A minimal vanishing product]\label{witness}
Suppose $\prod_i d_i^{s_i-1}$ vanishes minimally under deletion,
where $2\le s_i\le p$. Distinguish a label $*$ and put $t=s_*-1$.
Assume $s_i<p$ off $*$. There exist integers $1\le j\le t$,
$c,h\ge1$ and a set $S\ni *$ such that
\begin{equation}\label{terminaltrace}
 s(S)=ph+j+c,\qquad
 H^{k_0}\bigl(M_L,p(m-|S|+h)\bigr)\ne0 ,
\end{equation}
where $L$ is the restriction of the dual list to the complement
of $S$, in its span of dimension $k_0$. In particular, if this
group satisfies $pk_0-p(m-|S|+h)\le\Delta(L)$, then
\begin{equation}\label{terminalcost}
                    \delta_a(D)\ge a(S)-ph .
\end{equation}
\end{lemma}

\begin{proof}
No primal label is a coloop (a label whose deletion lowers rank).
Such a label splits off a separate variable to a power below $p$,
contradicting minimality. Thus all dual labels are nonzero. The
dual has no coloop either, since no relation among the $d_i$ is
supported on one label. Put $x=z_*$.

\casehead{Choose a coefficient}
Deleting $*$ gives a nonzero product. The dual of the deletion is the
projection along $x$, since the new relation space is the kernel of
the coordinate $x$ on the old one. Lift the witness of
Lemma~\ref{traceequiv} from $W/kx$ and multiply by $x^{p-1}$, using
coordinates beginning with $x$. This gives
\begin{equation}\label{chosen}
 \tau_W\left(x^j\prod_i z_i^{u_i}\right)\ne0,\qquad
 |u|+j=(p-1)m,\qquad 0\le u_i\le b_i,\qquad 1\le j\le t ,
\end{equation}
initially with $u_*=b_*$ and $j=t$. The choice $j=0$ is impossible by
Lemma~\ref{traceequiv}. Minimize $j$, then maximize the dimension of
\[
                 K=\Span\{z_i:u_i<b_i\}.
\]
If $x\in K$, expanding one factor $x$ in these labels reduces $j$,
a contradiction. Thus $c=\codim_W K\ge1$ and $C=\{i:z_i\notin K\}$
contains $*$. Every $i\in C$ has $u_i=b_i$. The nonzero images modulo
$K$ span a $c$-space without coloops, so $|C|\ge c+1$.

\casehead{Detect a top class}
Let $L=E\cap K$, $F=x^j\prod_{i\in C}z_i^{b_i}$ and
$d_0=(p-1)m-j-b(C)$. On $\cP_{d_0}(M_L)$ the functional
$f\mapsto\tau_W(Ff)$ is nonzero by \eqref{chosen}, since the unused
inside copies span $K$. It kills every top boundary, after identifying
top forms on $K$ with their scalar coefficients in a fixed volume form.
Indeed, these boundaries are spanned by coordinate derivatives
of central generators of degree $d_0+1$.
Extend a coordinate derivative $\partial$ on $K$ to $W$ and take
a central generator $g$ of degree $d_0+1$. Then
\[
                  \tau_W(F\partial g)=-\tau_W((\partial F)g).
\]
A term obtained by differentiating $x^j$ has smaller $j$ and
therefore zero trace. Differentiating an outside factor $z_i^{b_i}$
instead frees one copy of $z_i$. The unused copies of $g$ span $K$,
so this term has unused span containing $K+kz_i$, strictly larger
than $K$. Its trace vanishes by the second choice. This proves
\[
       H^{m-c}(M_L,pm-j-b(C)-c)\ne0 .
\]

\casehead{Restrict until the weight is divisible by $p$}
Apply the restriction rule repeatedly. Dimension drops, and in
dimension zero the only possible weight is zero. Let $S$ be the
union of $C$ and the subsequent removed sets. The last weight is
\[
 pm-j-c-b(S)=p(m-|S|)+s(S)-j-c.
\]
Since $s(S)\ge t+1+2c>j+c$, this proves \eqref{terminaltrace}.
The remaining list spans the final space, since its central space
is nonzero. For every subspace in this last space the test
\eqref{deficiency} can also be made in $W$, giving
\[
 \Delta(L)\le\Delta_W(E)-p(m-k_0)+p|S|-a(S).
\]
Combine this with the assumed group bound and \eqref{dualdef}.
\end{proof}

The distinction between \eqref{terminaltrace} and
\eqref{terminalcost} matters. For the linear threshold we will
use only the inequality. For the classification we need the
cohomology group itself.

\section{Bounding the weight of a central class}\label{central}
The trace argument of Lemma~\ref{witness} needs a bound in top
exterior degree. For Theorem~\ref{main:F} we will need the same
bound in every exterior degree. We obtain both from a periodic
resolution of the derivative operators.

Assume throughout this section that $p$ is odd. On a list $E=(z_i)$
of nonzero labels in an $m$-space $W$, choose integers $1\le s_i<p$
and real weights
\[
       0<A\le p/2,\qquad \max\{s_i,A\}\le a_i\le p.
\]
Recall $b_i=p-s_i$, $M_E=\sum_i b_i[z_i]$ and the deficiency
$\Delta(E)$ of \eqref{deficiency}. For $T$ a set of indices and
$h\ge1$ an integer, consider the condition
\begin{equation}\label{tatecross}
       s(T)>hp\quad\Longrightarrow\quad a(T)+A\ge(h+1)p .
\end{equation}
It suffices to test inclusion-minimal sets crossing $hp$.
The condition passes to sublists and projections, with zero images
discarded. In particular the stronger test
\begin{equation}\label{cross}
       s(T)>hp\quad\Longrightarrow\quad a(T)\ge(h+1)p
\end{equation}
always suffices, taking $A=1$.

\begin{theorem}[Weighted cohomology estimate]\label{centralbound}
Under \eqref{tatecross}, the ordinary central complex satisfies
\begin{equation}\label{cohbound}
             H^j(M_E,w)\ne0\quad\Longrightarrow\quad pj-w\le\Delta(E).
\end{equation}
\end{theorem}

The extra $A$ in \eqref{tatecross} matters even for equal powers.
Take $s_i=s\ge2$ and $a_i=A=p/2$. If $p>2s$, then $s|T|>hp$
implies $|T|\ge2h+1$, as required. This includes the family
\begin{equation}\label{uniformfamily}
       p=3s-1,\qquad s_i=s,\qquad a_i=A=p/2,
\end{equation}
where \eqref{cross} fails on three labels. At $s=2$ this recovers
the characteristic-five estimate of Wang and Yang
\cite[Theorem~4]{WaY}.

\subsection{A hyperplane calculation}
For a hyperplane $K\le W$ write $\deg_K f$ for the degree in a
coordinate transverse to $K$ in $\Sym W=(\Sym K)[x]$. It is independent
of the choice of $x\notin K$. Set $\deg_K0=-\infty$ and apply the
definition coefficientwise to forms.

\begin{lemma}[Central membership and division]\label{membership}
A homogeneous polynomial $f$ of degree $d$ belongs to $\cP_d(M)$
if and only if $\deg_K f<|M\del K|$ for every hyperplane $K$.
In particular, if $M$ contains $p$ copies of $x\ne0$, then
\begin{equation}\label{division}
 \cC^j(M,w)\cap\left(x^p\Sym W\otimes\bigwedge^j W\right)
     = x^p\cC^j(M-p[x],w-p).
\end{equation}
\end{lemma}
\begin{proof}
The membership test is \cite[Lemma~2]{WaY}. Necessity follows because
a generating product leaves an unused occurrence outside each hyperplane.
For the converse use induction on $|M|$. The zero-dimensional case
is immediate and a nonspanning list allows only zero. Choose a copy $x$.
The tests at hyperplanes containing $x$ descend modulo $x$ to the
projected list, with zero images discarded. By induction the image
of $f$ is a sum of central products. Lift them, leaving $x$ unused,
so that the lifts are central in $W$. Subtract them from $f$ and divide
the difference by $x$. Its transverse degree drops by one at each
hyperplane missing $x$ and is unchanged at the others. Induction for
the deletion proves the test. The same calculation with $x^p$
gives \eqref{division}.
\end{proof}

\begin{lemma}[Adding one copy]\label{addcopy}
Let $x\ne0$. The quotient of $\cC(M+[x],w)$ by $\cC(M,w)$ is the
direct sum over hyperplanes $K$ missing $x$ of the following complexes.
Write $n_K=|M\del K|$. In degree $j$ the summand at $K$ is
\begin{equation}\label{hyperquot}
          \bigoplus_{\epsilon=0,1}
          \cC^{j-\epsilon}(M\cap K,w-n_K-\epsilon).
\end{equation}
Only $\epsilon=0$ occurs in the relative quotient for $\cC_x$.
\end{lemma}
\begin{proof}
As in \cite[Lemma~3]{WaY}, split $W=K\oplus kx$, take the
coefficient of $x^{n_K}$, and put $\dd x$ last when present. In a
generating product attaining this power exactly one outside copy is
unused. Its unused inside copies therefore span $K$. Only hyperplanes
spanned by sublists can contribute, so the direct sum has finite support
even over infinite fields. Differentiation in $x$ lowers the transverse
degree, leaving just the inside differential on the coefficient.
In particular on each scalar summand the derivative in $x$ acts by
zero and the inside derivatives act as usual.
Lemma~\ref{membership} identifies the common kernel with the old complex.

To lift the summand at $K$, multiply an inside coefficient by the
product of the $n_K$ old outside copies, normalized to have leading
coefficient one. This leaves the added $x$ unused. At any other
hyperplane $J$, the inside test at $J\cap K$ bounds the transverse
degree of the lift by
\[
   |(M\cap K)\del J|-1+|(M\del K)\del J|=|M\del J|-1 .
\]
Thus this lift contributes only at $K$. Projecting the exterior factors
modulo $\dd x$ proves the relative statement.
\end{proof}

\casehead{Saturation along a line}
After adding more than $\max(w,0)$ copies of $x$, the scalar tests at
hyperplanes missing $x$ are automatic. In a splitting along $x$, the
remaining tests hold coefficientwise in powers of $x$ and are exactly
the tests for the projected multiset $\ol M$ on $W/kx$, omitting zero
images. Thus the resulting complex is the weight-$w$ part of the tensor
product of the ordinary polynomial de Rham complex of the line and the
central complex on the projection. In exterior degree $\epsilon=0,1$,
nonzero line cohomology has weight $v\ge p\epsilon$, by
$\dd(x^v)=v x^{v-1}\dd x$. For the relative complex the line contributes
only scalar powers. We use the K\"unneth formula over $k$ in both cases.

\subsection{Excess and Euler contraction}
Define
\[
     X_E(j,w)=pj-w-\Delta(E),\qquad B(T)=a(T)-s(T)\ge0 .
\]
Projection along a line cannot increase $\Delta$, since the projected
tests correspond to subspaces containing the line. For a hyperplane $K$
write $L=E\cap K$ and $T=\{i:z_i\notin K\}$. Testing subspaces of $K$
in $W$ gives
\begin{equation}\label{defrest}
 \Delta_K(L)\le\Delta_W(E)-p+\sum_{i\in T}(p-a_i).
\end{equation}
For $N_t=M_E+t[x]$, consider the addition $N_t\to N_{t+1}$.
At $K$ missing $x$ the old outside count is $b(T)+t$.
In quotient degree $j-c$ the corresponding summand has excess
\begin{align}
 &X_L(j-c-\epsilon,w-b(T)-t-\epsilon)\notag\\
 &\hspace{16mm}\ge X_E(j,w)+p(1-c)+B(T)+t-(p-1)\epsilon .
 \label{excessshift}
\end{align}
This also holds for negative $t$ when the indicated copies can be
removed. We use $c=0$ for surjectivity on $H^j$ and $c=1$ for
injectivity. For the latter, the connecting map vanishes whenever
every quotient class in degree $j-1$ has a closed lift.
For example, the term with $c=\epsilon=1$ has
\begin{equation}\label{early}
 X_L(j-2,w-b(T)-t-1)\ge X_E(j,w)-p+1+B(T)+t.
\end{equation}
We will see how the periodic resolution improves this lower bound.

\begin{lemma}[Euler restriction]\label{eulerres}
If $H^j(M_E,w)\ne0$ and $p\nmid w$, some hyperplane $K$ gives
\[
 H^{j-1}(M_L,w-b(T))\ne0,\qquad
 X_L(j-1,w-b(T))\ge X_E(j,w)+B(T).
\]
\end{lemma}
\begin{proof}
Choose a cycle $\alpha$ representing a nonzero class. Euler contraction
$\iota$ replaces a differential by its variable with the usual
alternating signs. Since $\dd\iota+\iota\dd=w$, the form
$\eta=\iota\alpha/w$ is an ambient primitive. In particular $j\ge1$.
For each $K$ the only possible violation of central membership in $\eta$
is its coefficient at transverse degree $b(T)$. It comes from contracting
the transverse differential at degree $b(T)-1$. It therefore has only
inside exterior factors and is central on $K$ by the unused spanning
condition. It is closed there because $\dd\eta=\alpha$ is central.

If this coefficient is exact, lift an inside primitive by multiplying
by the normalized old outside product as in Lemma~\ref{addcopy}.
Subtract its differential from $\eta$. This removes the violation at
$K$ without creating one at another hyperplane. There are only finitely
many possible violations, since the inside copies must span $K$.
If all coefficients were exact we would obtain a central primitive,
a contradiction. A surviving class gives the assertion by
\eqref{defrest}.

We record a stronger form for later use. Let $R_K$ be the outside
product, normalized to be monic in a transverse variable, and let
$\alpha_K$ be the closed coefficient of $\eta$ just described.
Subtracting all $R_K\alpha_K$ from $\eta$ gives a central cochain,
by the same tests. Differentiating shows that the classes
$[\dd R_K\wedge\alpha_K]$ span the cohomology in question.
Indeed the operation $\dd R_K\wedge{}-$ preserves centrality,
since it frees an outside copy, and it sends boundaries to boundaries
up to sign.
\end{proof}

\subsection{The periodic resolution}
In coordinates $X_1,\dots,X_m$ on $W$ let $U_i=\partial/\partial X_i$.
The space $\cP(M)=\bigoplus_d\cP_d(M)$ is a module over
$R=k[U_1,\dots,U_m]/(U_i^p:1\le i\le m)$. Over one truncated
polynomial ring the alternating maps $U_i$ and $U_i^{p-1}$ give a
free resolution of $k$. The image of each map is the kernel of the
next, and the cokernel of $U_i$ is $k$. Tensor these resolutions over
$k$ and use coefficients in $\cP(M)$. This gives a Tate resolution
\cite{Tate} with coefficients, whose homology is
$\operatorname{Tor}^R_g(k,\cP(M))$.

More explicitly, put $h(2a+\epsilon)=pa+\epsilon$ for $a\ge0$,
$\epsilon=0,1$. In shift $\nu\in\mathbb Z$ the chain groups are
\begin{equation}\label{tatechains}
 \mathcal T_g(M,\nu)=
 \bigoplus_{\substack{k_i\ge0\\ \sum k_i=g}}
 \cP_{\nu+\sum_i h(k_i)}(M)\,[k_1,\dots,k_m].
\end{equation}
The differential $\delta$ lowers a positive $k_i$ by one and applies
to the coefficient
\[
 (-1)^{k_1+\cdots+k_{i-1}}
 \begin{cases}
  U_i,&k_i\text{ odd},\\
  U_i^{p-1},&k_i\text{ even}.
 \end{cases}
\]
Write $T_g(M,\nu)$ for the homology. Using a volume form on $W$ we obtain in degree zero
\begin{equation}\label{tatetop}
 T_0(M,\nu)=\cP_\nu(M)\Big/\sum_i U_i\cP_{\nu+1}(M)
              \simeq H^m(M,\nu+m).
\end{equation}
The proof of the next estimate uses all homological degrees together.
When a class in degree $g$ disappears on adding a copy, the connecting
map starts in quotient degree $g+1$.

\begin{theorem}[Periodic estimate]\label{tatebound}
Under \eqref{tatecross}, for every $g\ge0$ and every integer $\nu$,
\begin{equation}\label{tateexcess}
 T_g(M_E,\nu)\ne0\quad\Longrightarrow\quad
 \Gamma_E(g,\nu):=(p-1)m-\nu-(p-A)g-\Delta(E)\le0 .
\end{equation}
\end{theorem}

\casehead{Coordinates on the resolution}
We must be able to adapt the coordinates separately to each
hyperplane in Lemma~\ref{addcopy}. In the free resolution write
$[2a+\epsilon]$ in coordinate $i$ as $e_i^\epsilon y_i^{[a]}$.
The $e_i$ are exterior generators, and the $y_i$ have commuting
divided powers with
$y_i^{[a]}y_i^{[b]}=\binom{a+b}{a}y_i^{[a+b]}$. For the generating
series $Y_i(z)=\sum_{a\ge0}y_i^{[a]}z^a$ the differential is the
graded derivation given by
\[
       \delta e_i=U_i,\qquad \delta Y_i(z)=zU_i^{p-1}e_iY_i(z).
\]
The product rule follows from Pascal's identity. We use formal
series coefficient by coefficient.

\begin{lemma}[Changing coordinates]\label{tatechange}
A change of basis gives a chain isomorphism preserving $g,\nu$
and commuting with inclusions of coefficient spaces. Its entries
on the chain generators are polynomials in the derivatives, and it
transforms the $e_i$ by the same linear substitution as the $U_i$.
\end{lemma}
\begin{proof}
Permute the generators for a permutation. For $U'_i=cU_i$ take
$e'_i\mapsto ce_i$ and $Y'_i(z)\mapsto Y_i(c^p z)$.
It remains to treat $U'_1=U_1+cU_2$, fixing the other derivatives.
Put
\[
   f=c\sum_{a=0}^{p-2}(-c)^a U_1^{p-2-a}U_2^a .
\]
Fix the generators in the other coordinates and send
\[
 e'_1\longmapsto e_1+ce_2,\qquad
 Y'_1(z)\longmapsto Y_1(z)Y_2(c^pz)(1+zf e_1e_2).
\]
Each factor in the series substitution satisfies
$Y(z)Y(w)=Y(z+w)$, so this respects the divided powers.
The binomial coefficients $\binom{p-1}{a}=(-1)^a$ in $k$ give
\[
 (U_1+cU_2)^{p-1}(e_1+ce_2)=
 U_1^{p-1}e_1+c^pU_2^{p-1}e_2+f(U_1e_2-U_2e_1).
\]
This is the identity needed for the differential. The order $p-2$
of $f$ accounts for the difference in scalar degrees between one
divided generator and two exterior generators in \eqref{tatechains}.
The substitution is triangular in the total divided degree $\sum \alpha_i$ for $k_i=2\alpha_i+\epsilon_i$,
with invertible diagonal given by the exterior shear and the
divided-power shear with coefficient $c^p$. All entries preserve
every derivative-stable coefficient space.
\end{proof}

\subsection{Restriction in the periodic complex}
Fix $x\ne0$ and put $N_t=M_E+t[x]$ for $t\ge0$. For the addition
$N_t\to N_{t+1}$ and a hyperplane $K$ missing $x$, retain
$L=E\cap K$, $T=\{i:z_i\notin K\}$. By Lemmas~\ref{addcopy}
and~\ref{tatechange}, the quotient homology in degree $g+c$ is the
direct sum, over $K$ and transverse indices $0\le q\le g+c$, of
\begin{equation}\label{tatequot}
             T_{g+c-q}(M_L,\nu+h(q)-b(T)-t).
\end{equation}
Indeed the quotient splits first as a sum of derivative modules.
Use $W=K\oplus kx$ on the summand at $K$. Both transverse maps
are zero, so each transverse index gives an inside complex.

Write $\Gamma=\Gamma_E(g,\nu)$. By \eqref{defrest} the excess
of \eqref{tatequot} satisfies
\begin{equation}\label{tategain}
 \Gamma_{\rm in}\ge
 \Gamma+1-(p-A)c+(p-A)q-h(q)+B(T)+t.
\end{equation}
For $c=0$ the gain is at least one, since
$(p-A)q-h(q)=a(p-2A)+\epsilon(p-A-1)\ge0$ for $q=2a+\epsilon$.
For $c=1$ the gain is at least
\begin{equation}\label{tateparity}
 \begin{cases}
       B(T)+t+a(p-2A), &q=2a+1,\\
       1-p+A+B(T)+t+a(p-2A), &q=2a .
 \end{cases}
\end{equation}
The second line gains $A$ over \eqref{early} even at $a=0$.
The next lemma allows repeated use of the first line.

\begin{lemma}[Periodic Euler restriction]\label{tateeuler}
If $T_g(M_E,\nu)\ne0$ and $p\nmid\nu+m$, some hyperplane $K$ and
integer $a\ge0$ give
\[
 T_{g-2a}(M_L,\nu+pa+1-b(T))\ne0,\qquad
 \Gamma_{\rm in}\ge\Gamma+B(T)+a(p-2A).
\]
The new shift plus the new dimension is congruent to
$\nu+m+s(T)$ modulo $p$.
\end{lemma}
\begin{proof}
We may extend scalars to an infinite field. Ranks are unchanged,
homology commutes with scalar extension and the maximum defining
$\Delta$ can be taken on spans of sublists. Each contributing
hyperplane is spanned by its inside labels, so it descends as well.

On chains with unrestricted polynomial coefficients put
$\mathcal L=\sum_i X_i e_i\wedge{}-$. This increases $g$ by one
at fixed shift. On the summand $k_i=2\alpha_i+\epsilon_i$ we have
\[
 \delta\mathcal L+\mathcal L\delta
   =\sum_i X_iU_i+m-\sum_i\epsilon_i=(\nu+m)\,\mathrm{id}.
\]
Indeed the part lowering divided powers anticommutes with
$\mathcal L$. The only possible commutator of $U_i^{p-1}$ with a
variable would be multiplied by $e_i\wedge e_i$. The last equality
uses the scalar degree in \eqref{tatechains}.

Let $z$ represent a nonzero class. The ambient primitive
$\eta=\mathcal L z/(\nu+m)$ becomes central after adding one
suitably chosen copy of $x$. By Lemma~\ref{membership},
multiplication by a variable can violate a test only if an old
coefficient reached transverse degree $b(T)-1$. A generating product
reaching it leaves exactly one outside copy unused, so the unused
inside copies span $K$. Choose $x$ outside these finitely many
hyperplanes.

The quotient cycle of $\eta$ cannot be a boundary, since subtracting
the differential of a lift would give an old primitive of $z$.
In coordinates adapted to $K$ its quotient component has an exterior
factor $e_x$. Indeed for the comparison $\Phi$ of
Lemma~\ref{tatechange}, the difference
\[
          \Phi(\mathcal L z)-\mathcal L_{\rm adapted}\Phi(z)
\]
has old central coefficients. The pairing of coordinates with
exterior generators is unchanged once the variables are commuted
past the entries of $\Phi$, and each commutator is again a polynomial in the derivatives.
Indeed $[P(U),X_i]=(\partial P/\partial U_i)(U)$, an identity
that descends modulo $U_i^p$ in characteristic $p$. Only multiplication by $x$ can now reach the
new transverse degree $b(T)$, and this term contains $e_x$.
Some nonzero quotient class thus has odd transverse index.
Apply \eqref{tatequot} and \eqref{tateparity} with $c=1,t=0$.
\end{proof}

\subsection{Proof of the estimates}
\begin{proof}[Proof of Theorem~\ref{tatebound}]
Choose a nonzero group with $\Gamma>0$ in least ambient dimension
and then with fewest labels, allowing all degrees and shifts. The
dimension is positive and the list spans. By Lemma~\ref{tateeuler},
$p\mid\nu+m$, since otherwise a restriction gives a failure in
smaller dimension.

\casehead{Add copies until the class disappears}
Fix any label $x=z_\ell$. In each fixed scalar degree the spaces
for $N_t$ stabilize, as in the ordinary calculation, to the
corresponding part of
\[
                k[x]\otimes\cP(\ol M_E)
\]
where the bar denotes projection modulo $x$, omitting zero images.
Only finitely many scalar degrees occur in chain degrees $g-1,g,g+1$
at shift $\nu$. On the line each block
$x^{ap},\dots,x^{ap+p-1}$ spans a free module over the truncated
derivative algebra, generated by $x^{ap+p-1}$. Its homology is
therefore concentrated in degree zero and represented by that
generator. By the K\"unneth formula a surviving class would give
projected homology at $(g,\nu-ap-p+1)$ of excess at least
$\Gamma+ap$, since projection cannot increase deficiency.
This contradicts smaller dimension.

Thus some addition $N_t\to N_{t+1}$ has a nonzero connecting map
from quotient homology in degree $g+1$ to old homology in degree $g$.
Choose a summand \eqref{tatequot} on which this map is nonzero.
The odd case of \eqref{tateparity} contradicts smaller dimension,
so $q=2a$.

\casehead{The first $s_\ell$ additions}
Suppose $0\le t<s_\ell$. Starting at the inside group, repeat
Lemma~\ref{tateeuler} until shift plus dimension is divisible by $p$.
The dimension decreases and in dimension zero only $(g,\nu)=(0,0)$
occurs. Let $S$ be the union of $T$ with the subsequent removed sets.
These sets are disjoint. The first inside shift plus dimension is
congruent to $s(T)-t-1$ modulo $p$, since $p\mid\nu+m$. Hence
\[
                   s(S)=hp+1+t,\qquad h\ge0,
\]
where $s(S)\ge s_\ell\ge1+t$ because the first hyperplane misses $x$.
By \eqref{tateparity} and Lemma~\ref{tateeuler} the final excess satisfies
\begin{align*}
 \Gamma_{\rm last}
 &\ge\Gamma+1-p+A+B(S)+t+a(p-2A)\\
 &=\Gamma+a(S)+A-(h+1)p+a(p-2A).
\end{align*}
For $h\ge1$ this contradicts \eqref{tatecross} and the estimate in
smaller dimension. For $h=0$ we have $S=T=\{\ell\}$ and
$t=s_\ell-1$. If $a\ge1$, the gain is at least $a_\ell-A\ge0$.
If $a=0$, multiply an inside cycle by $x^{b_\ell+t}$ with transverse
index zero. This gives a cycle whose image in the quotient has only the
prescribed component by Lemma~\ref{addcopy}. Its connecting class
therefore vanishes.

\casehead{All later additions}
Suppose $t\ge s_\ell$. In adapted coordinates lift an inside cycle
at the given transverse index by multiplying by the normalized
outside product of Lemma~\ref{addcopy}. Call the lift $\eta$.
Its boundary is old and every coefficient of $\eta$ is divisible
by $x^{b_\ell+t}$, hence by $x^p$. All derivative operators commute
with multiplication by $x^p$. By \eqref{division} applied to the
scalar coefficients,
\[
   \delta\eta/x^p\quad\text{is a cycle at }(g,\nu-p)
   \quad\text{on}\quad
   N_t-p[x]=M_{E\del\ell}+(t-s_\ell)[x].
\]
Here we divide in ordinary polynomials, where multiplication by $x^p$
is injective. Only the boundary has to lie in the old complex.

Deletion of $\ell$ increases deficiency by at most $p-a_\ell$.
Hence its excess at $(g,\nu-p)$ is at least $\Gamma+a_\ell>0$.
Its homology vanishes by minimality. Restoring $t-s_\ell$ copies
of $x$ preserves this vanishing, since \eqref{tategain} with $c=0$
excludes all quotient groups in degree $g$ by smaller dimension.
Thus $\delta\eta/x^p$ is a boundary. Multiplying a primitive by
$x^p$ gives an old primitive of $\delta\eta$, the final contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{centralbound}]
In top degree this is \eqref{tatetop} and Theorem~\ref{tatebound}
at $g=0$. For the other degrees choose a volume form and identify
ordinary forms of exterior degree $j$ with Koszul chains of index
$g=m-j$ by contraction into the volume form, choosing signs so that
the differentials agree. The weight $w$ corresponds to shift
$\nu=w-m$. These chains form the subcomplex of divided degree zero
in \eqref{tatechains}. Their excess is
\[
        X=pj-w-\Delta(E)=\Gamma_E(g,\nu)-Ag .
\]
Assume $X>0$ and argue by induction on $g$. Every ordinary cycle is
a periodic boundary by Theorem~\ref{tatebound}. Take a periodic
primitive. If its largest total divided degree is $a>0$, the
coefficients of the divided monomials of degree $a$ are ordinary
cycles. Their index is $g+1-2a<g$, their shift is $\nu+pa$, and
their ordinary excess is $X+p(a-1)>0$. By induction they are
ordinary boundaries. Multiply their ordinary primitives by the
same divided monomials and subtract the periodic differentials
from our primitive. This eliminates degree $a$ and changes only
lower degrees. Repeating leaves an ordinary primitive.
\end{proof}

\section{The linear bound and additional factors}\label{linear}
A minimal vanishing product forces a set of labels crossing a
multiple of $p$. We now measure how much extra weight has to be
present on such a set.

\subsection{A rank test with an additive allowance}
Let $D=(d_i)_{i\in I}$ be the primal list, and let $2\le s_i<p$.
Use the numerical hypotheses of Theorem~\ref{tatebound}, including
\eqref{tatecross}. For an integer $v$ put
\begin{equation}\label{lambda}
  \Lambda_v=\min_{\substack{T\subseteq I,\ h\in\mathbb Z_{\ge1}\\
                             s(T)\ge hp+v}}\bigl(a(T)-hp\bigr),
       \qquad \min\varnothing=+\infty .
\end{equation}
The two relevant values of $v$ account for the difference between an
ordinary label and an extra form.

\begin{theorem}[Trace criterion]\label{tracecriterion}
Put $G=\prod_i d_i^{s_i-1}$ and $\delta=\delta_a(D)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\delta<\Lambda_2$, then $G\ne0$ in $B_p(V)$.
\item For an integer $1\le t<p$, if $\delta<\Lambda_{1-t}$, then
$G\ell^t\ne0$ for every nonzero $\ell\in V$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), take a deletion-minimal vanishing sublist and distinguish
any label. Its $\delta_a$ is at most $\delta$. The remaining dual list
in Lemma~\ref{witness} inherits \eqref{tatecross}. Apply
Theorem~\ref{tatebound} at $g=0$ using \eqref{tatetop}. Hence \eqref{terminaltrace} and
\eqref{terminalcost} give
\[
           s(S)\ge ph+2,\qquad \delta\ge a(S)-ph\ge\Lambda_2 ,
\]
a contradiction.

For (ii), $\Lambda_{1-t}\le\Lambda_2$ implies $G\ne0$ by (i).
Append $\ell$ with $s_*=t+1$ and $a_*=p$. If the resulting product
vanishes, a minimal vanishing sublist must contain $*$. Its
$\delta_a$ is at most $\delta+p$. Distinguish $*$, so the cohomology
estimate is needed only on the original labels, even when $s_*=p$. For $T=S\del\{*\}$,
the same two formulas give
\[
   s(T)=ph+j+c-t-1\ge ph+1-t,\qquad
   \delta+p\ge a(T)+p-ph.
\]
Thus $\delta\ge\Lambda_{1-t}$, again impossible.
\end{proof}

\subsection{Equal powers and rounding}
Write $P=P_D$. For real $\rho\ge1$ put
\[
 m_\rho(D)=\max_{T\subseteq I}(|T|-\rho\rk D_T)
          =\max_{X\le V}(|D\cap X|-\rho\dim X).
\]
For integral $\rho$ this is the deletion count of
Section~\ref{capacities}. We first keep $\rho$ real, since the
fractional part matters for additional factors.

\begin{cor}[Uniform powers]\label{allowance}
Let $2\le s<p$, $q=\floor{p/s}$ and
$1\le\rho\le\min\{q,(q+2)/2\}$. In $B_p(V)$ one has
\begin{align}
 m_\rho(D)<\ceil{(p+2)/s}-\rho
      &\quad\Longrightarrow\quad P^{s-1}\ne0,\label{bonus}\\
 m_\rho(D)<\ceil{(p+1-u)/s}-\rho
      &\quad\Longrightarrow\quad P^{s-1}\ell^u\ne0
                  \qquad(0\ne\ell\in V,\ 1\le u<p).
                  \label{powerextra}
\end{align}
In particular let $r\ge2$, $L\ge0$ be integers, $m_r(D)\le L$
and $p>2(r-1)s$. Then $P^{s-1}\ne0$ if $p\ge(r+L)s-1$.
If $u=p-(r+L)s\ge1$, the conclusion of \eqref{powerextra}
holds with this $u$.
\end{cor}
\begin{proof}
Take $s_i=s$, $a_i=a=p/\rho$ and $A=\min\{a,p/2\}$.
Since $\rho\le q$, we have $s\le a$. For $sN>hp$ we have
$N\ge hq+1$. If $q=1$ then $\rho=1$ and $N\ge h+1$
suffices. For $q\ge2$ and $\rho\ge2$ we have
\[
 N+1-(h+1)\rho\ge hq+2-(h+1)(q+2)/2
                  =(h-1)(q-2)/2\ge0 .
\]
For $q\ge2$ and $\rho<2$ use
$N\ge2h+1\ge(h+1/2)\rho$. Thus
$N+A/a\ge(h+1)\rho$ in every case, proving \eqref{tatecross}.

Now $\delta_a(D)=a m_\rho(D)$ and
\[
 \frac{\Lambda_v}{a}\ge
 \min_{h\ge1}\left(\ceil{\frac{hp+v}{s}}-h\rho\right)
 =\ceil{\frac{p+v}{s}}-\rho .
\]
Indeed increasing $h$ by one increases the ceiling by at least
$q\ge\rho$. Use Theorem~\ref{tracecriterion} with $v=2$ and
$v=1-u$. For the integral assertions $q\ge2r-2\ge r$, so we
can take $\rho=r$. The two ceilings exceed $r+L$ under the
respective hypotheses.
\end{proof}

For instance, taking $\rho=(q+1)/2$ and writing $r_0=p-qs$, the
right side of the test in \eqref{bonus} is
$\rho+\mathbf1_{\{r_0=s-1\}}$.
In \eqref{powerextra} it is $\rho$ for $1\le u\le r_0$.
When $q\ge2$ the larger choice $\rho=(q+2)/2$ permits a higher
density before one starts counting excess.

\begin{cor}[Two bases and an extra direction]\label{twoliftpower}
Let $p=3s-1$ be prime, $s\ge2$. For every list $D$ with
$m_2(D)\le1$ one has $P_D^{s-1}\ne0$ in $B_p(V)$.
If $D$ has density at most two, then for every nonzero $\ell$
\[
      P_D^{s-1}\ell^{s-1}\ne0 .
\]
Consequently in density two multiplication by $P_D^t$ is injective
through degree $s-t$ for $1\le t\le s-1$.
\end{cor}
\begin{proof}
Since $p>2s$, take $r=2$ in Corollary~\ref{allowance}, first with
$L=1$ and then with $L=0$. The latter gives $u=p-2s=s-1$.
Apply Lemma~\ref{differentiate} with $G=P_D^t$, $R_0=P_D$
and $d=s-t$.
\end{proof}

At $s=2$ this settles $Q=5$ in Theorem~\ref{main:A}.
Together with Section~\ref{twosec}, this proves Theorem~\ref{ajt}
in every field claimed there.

\begin{proof}[Proof of Theorem~\ref{main:B}]
Put $s=t+d$. Since $p>2(r-1)s\ge rs$, Corollary~\ref{allowance}
with $L=0$ gives $P^{s-1}\ne0$ and
$P^{s-1}\ell^{p-rs}\ne0$ for every nonzero $\ell$. In particular
$P^{s-1}$ has no linear annihilator. Apply
Lemma~\ref{differentiate} with $G=P^t$ and $R_0=P$.
The same proof works when $m_r(D)\le L$ and $p>\max\{2(r-1),r+L\}s$.

For degrees zero and one take $t=d=1$, which gives $p\ge4r-3$.
Adding $L$ arbitrary nonzero forms increases $m_r$ by at most $L$.
Apply the nonvanishing assertion of Corollary~\ref{allowance} to
the enlarged list with $s=2$. The product survives whenever
\begin{equation}\label{linearallowance}
                       L\le (p+1)/2-r .
\end{equation}
For $p\ge4r-1$ this includes $\ceil{(p+1)/4}$ extra forms.
\end{proof}

For example, at $p=17$ and $r=5$ we may exclude four additional
affine hyperplanes by the leading-term argument of
Proposition~\ref{grid}. With the original list,
\eqref{powerextra} also gives $P\ell^7\ne0$ for every nonzero
$\ell$. This last test is on powers of linear forms.
It does not establish injectivity on all polynomials of degree seven.

\subsection{Unequal powers and low density}
\begin{cor}[A graded bound for unequal multiplicities]\label{mixedlinear}
Let $p$ be odd, $C=(p+1)/2$, $d\ge1$, and $1\le e_i\le C-d$.
If
\begin{equation}\label{mixedlinearineq}
  \max_{T\subseteq I}\left(\sum_{i\in T}(e_i+d)-C\rk D_T\right)< C-1 ,
\end{equation}
then multiplication by $\prod_i d_i^{e_i}$ is injective through
degree $d$ in $B_p(V)$.
\end{cor}
\begin{proof}
Set $s_i=e_i+d$ and $a_i=ps_i/C$, with $A=1$. Then $s(T)>hp$ implies
$s(T)\ge hp+1\ge(h+1)C$, proving \eqref{cross}. Also
$\Lambda_0\ge(p/C)(p-C)=(p/C)(C-1)$. Apply
Theorem~\ref{tracecriterion} with $t=1$, then Lemma~\ref{differentiate} with $R_0=P_D$.
\end{proof}

Grouping proportional forms before applying \eqref{mixedlinearineq}
charges $d$ only once per direction, provided the resulting exponents
satisfy the individual bound. For example, in characteristic $13$
take $x^4y^4(x+y)$ in the plane. With $d=3$ the three costs are
$7,7,4$. The maximum in \eqref{mixedlinearineq} is $4<6$, so this
product acts injectively through degree three.

For low density we may take $s$ just above $p/2$.
The pair test in \eqref{tatecross} is then attained with equality.

\begin{cor}\label{halfpower}
Let $p\ge5$ be prime. If
$3|D\cap X|\le4\dim X+3$ for every subspace $X$, then
$P_D^{(p-1)/2}\ne0$ in $B_p(V)$. If $3|D\cap X|\le4\dim X$
for every $X$, multiplication by $P_D^t$ is injective through
degree $(p+1)/2-t$ for $1\le t\le(p-1)/2$.
\end{cor}
\begin{proof}
Take $s_i=s=(p+1)/2$, $a_i=a=3p/4$ and $A=p/2$.
If $sN>hp$ then $N\ge2$ and
\[
       aN+A-(h+1)p\ge (p-2)N/4+1-p/2\ge0 .
\]
This proves \eqref{tatecross}. For $sN\ge hp+2$ we have $N\ge3$.
If $N=3$ then $h=1$ and $aN-hp=5p/4$. For $N\ge4$ we have
$aN-hp\ge (p-2)N/4+2\ge p$.
Thus $\Lambda_2\ge p$, whereas $\delta_a(D)\le3p/4$.
Apply Theorem~\ref{tracecriterion}(i). Under the stronger
hypothesis we may first append any nonzero $\ell$. Then
$P_D^{s-1}\ell^{s-1}\ne0$ and Lemma~\ref{differentiate} gives
the stated degrees.
\end{proof}

Theorem~\ref{repeatthm} below thus applies with $u=(p-1)/2$
under the stronger hypothesis. On a single line the first
hypothesis permits two copies of the same form, so the power
$(p-1)/2$ in the nonvanishing assertion cannot be increased.

\subsection{Products of additional linear forms}
Combining the trace criterion with the first row of the independent-set
complex gives the full pencil bound for split multipliers in a linear
range of characteristics.

\begin{prop}[Split multipliers]\label{splitmult}
Let $r\ge2$ be an integer and $p\ge5r-4$. If $D$ has density
at most $r$, its product remains nonzero in $B_p(V)$ after
multiplication by any $p-2r$ nonzero linear forms.
\end{prop}
\begin{proof}
Put $\rho=(p+3)/4>r$. Corollary~\ref{allowance} at $s=2$ with
$q=(p-1)/2$ gives, for every list $F$,
\[
                 m_\rho(F)<\rho\quad\Longrightarrow\quad P_F\ne0 .
\]
Suppose a list $F$ consisting of $D$ and at most $p-2r$ added
forms has zero product, and choose such a failure in least dimension
$n$. Then $m_\rho(F)\ge\rho$. Let $X$ maximize
$|F\cap X|-\rho\dim X$. It is nonzero. If $X$ is proper, the
restriction has nonzero product by minimality. The quotient of the
outside list has density at most $\rho$, by testing all preimages
containing $X$. Its product therefore survives too, contrary to
Lemma~\ref{split}. Hence the whole space maximizes and
\[
       \rho\le |F|-\rho n\le p-2r-(\rho-r)n,
       \qquad n\le\frac{p-2r-\rho}{\rho-r}<2+\frac pr .
\]
The strict inequality is equivalent to $p(p+3-5r)+9r>0$.
This is immediate for $p\ge5r-3$, and at $p=5r-4$ the left side
is $4r+4$.

In particular $|F|<2p$. The added product is a nonzero multiplier
of degree $d\le p-2r$. Apply Lemma~\ref{detect} to $D$ after
combining proportional labels, whose multiplicities are at most
$r<p$. In row $s\ge2$ the detected degree $|D|+d-sp$ would
be negative. In row one it is at most $|D|-2r$, and the sum of
multiplicities plus the number of directions in any subspace $Y$
is at most $2r\dim Y$. Theorem~\ref{thm:log} with $u=2r$ excludes
this row as well.
\end{proof}

The number of additional factors is sharp. In a plane pair $2r$
distinct $\F_p$-directions into bases. The remaining $p+1-2r$
directions complete the pencil \eqref{pencil}, whose product is
zero in $B_p$. Proposition~\ref{splitmult} treats products of linear
forms. Injectivity on every polynomial through degree $p-2r$ is
the stronger assertion of Theorem~\ref{main:C} in its stated range.

\casehead{Why the coefficient $4$ occurs}
Suppose $s_i=2$, $|I|=rn\ge m=(p+1)/2$ and $\delta_a(D)=0$.
The average weight $\bar a=a(I)/(rn)$ is at most $p/r$.
Test \eqref{tatecross} on every $m$-subset and average. Since
$A\le\bar a$ we obtain
\[
               2p\le m\bar a+A\le(m+1)p/r .
\]
Thus $p\ge4r-3$ is necessary for this zero-deficiency test,
even with nonconstant weights. With \eqref{cross} the same calculation
gives $p\ge4r-1$. This argument leaves open the possibility of
simultaneous avoidance at smaller primes.

\section{Trading multiplicity for degree over extensions}\label{digits}
We now use the same substitution \eqref{hasse} when the desired
degree may exceed $p$. For instance, the first nonzero Hasse derivative of $x^{p^2}$
of positive order has order $p^2$. Formula \eqref{powerkernel} leaves
precisely such a power, which we can remove by changing the truncation.

For a power $h$ of $p$,
write $g^{[h]}=g(x_1^h,\ldots,x_n^h)$ and let $g^{(h)}$ denote
the polynomial obtained by raising the coefficients to the $h$th
power. For $q$ a positive power of $p$, division of exponents by
$h$ gives
\begin{equation}\label{residues}
 B_{hq}(V)=\bigoplus_{0\le\beta_i<h}x^\beta B_q(V)^{[h]},
 \qquad x^\beta g^{[h]}P^h=x^\beta(gP^{(h)})^{[h]} .
\end{equation}
Thus multiplication by $P^h$ preserves each summand. In monomial
bases, the matrix for $P^{(h)}$ is obtained from that for $P$ by
raising every entry to the $h$th power. The ranks agree by the same
identity on minors, even if the coefficient field is imperfect.

In particular an initial annihilator degree $a$ for $P$ at
truncation $q$ becomes $ha$ for $P^h$ at truncation $hq$.
Indeed the first kernel in the summand $\beta$ has degree
$ha+|\beta|$, minimized at $\beta=0$.

\subsection{Repeating a base-\texorpdfstring{$p$}{p} digit}

\begin{theorem}[Repeated digits]\label{repeatthm}
Let $P$ be a product of nonzero linear forms in positive dimension.
Suppose $1\le u\le p-1$ and multiplication by $P^u$ in $B_p(V)$ is
injective through degree one. For $Q=p^e$ put
\[
                       m_e=u\frac{p^e-1}{p-1}.
\]
For every $1\le t\le m_e$, multiplication by $P^t$ in $B_Q(V)$
is injective through degree $m_e+1-t$.
\end{theorem}
\begin{proof}
We may extend scalars to an algebraic closure, since matrix ranks
are unchanged. We first prove that $P^{m_i}\ell\ne0$ at truncation
$p^i$ for every nonzero linear form $\ell$ and every $1\le i\le e$.
The case $i=1$ is the hypothesis.
For the induction step choose a surviving monomial $cx^\beta$
of $\ell P^{m_i}$, so every $\beta_j<p^i$. It is alone in its
residue class modulo $p^i$, since any other term there would
have strictly larger degree. In \eqref{residues} with $h=p^i$
and $q=p$, multiplication by $(P^u)^{p^i}$ leaves this component
nonzero since $P^u\ne0$ at truncation $p$. This proves the claim
at $i+1$ because $m_{i+1}=m_i+up^i$.

Constants are now covered. A positive-degree kernel element of
degree at most $d=m_e+1-t<Q$ gives, by \eqref{powerkernel}
with $G=P^t$ and $R_0=P$,
\[
 P^{m_e+1-h}\ell^h=0\qquad(h=p^a\le d,\ \ell\ne0),
\]
since over the algebraic closure $L$ is an $h$th power. But
\[
      m_e-hm_{e-a}=\frac{u(h-1)}{p-1}\le h-1 .
\]
Multiplying up to exponent $hm_{e-a}$ gives
$(P^{m_{e-a}}\ell)^h=0$. The $h$th power map from $B_{Q/h}(V)$
to $B_Q(V)$ is injective by distinctness of the monomial images.
This contradicts the assertion just proved at $i=e-a$.
\end{proof}

\begin{cor}[Several forbidden values in fixed characteristic]\label{quarter}
For a list of density at most $r$, Theorem~\ref{repeatthm} applies
with
\[
          u=\floor{\frac{p-1}{2(r-1)}}-1\qquad(p\ge4r-3).
\]
For two bases this gives $u=(p-3)/2$.
In particular, for two bases over $\F_{5^e}$ one
may forbid $t$ values per coordinate, $1\le t\le(Q-1)/4$, and
interpolate through degree
\[
                          (Q+3)/4-t .
\]
At $t=(Q-1)/4$ the allowed set affinely spans and has at least
$Q^{n/2}$ points. Over $\F_{11^e}$ and $\F_{17^e}$, respectively,
the same spanning conclusion holds with up to $2(Q-1)/5$ and
$7(Q-1)/16$ forbidden values per coordinate.
\end{cor}
\begin{proof}
We have $2(r-1)(u+1)\le p-1$. Theorem~\ref{main:B} with
multiplier degree one gives the hypothesis of Theorem~\ref{repeatthm}.
Use Proposition~\ref{grid} with
$d=0$ for the count. A proper affine subspace lies in an affine
hyperplane, so degree-one interpolation gives the spanning assertion.
\end{proof}

The decomposition \eqref{residues} sometimes gives a larger degree.
For $h=Q/p$ and $L=\floor{(p-1)/(2(r-1))}\ge2$, assume $v=\ceil{t/h}\le L-1$.
Theorem~\ref{main:B} at truncation $p$ gives injectivity of $P_E^v$
through degree $L-v$. By \eqref{residues}, $P_E^{hv}$ and hence its
divisor $P_E^t$ act injectively through $h(L-v+1)-1$ at truncation
$Q$. In characteristic five, scaling the two-basis result for
$5^{e-b}$ by $5^b$ gives degree $2\cdot5^b-1$ at
$t=(Q-5^b)/4$ for $0\le b<e$.

\subsection{The pencil over a subfield}
Frobenius gives an exact scaling for multiplication. The field trace
gives the same scaling for the obstruction to interpolation.

\begin{cor}[Exact interpolation degrees]\label{trace}
Let $q$ be a power of $p$, let $a$ be a positive integer, $Q=q^a$ and $t=q^{a-1}$, and let $2r\le q$ and $n\ge2$.
Suppose that at truncation $q$ multiplication by $P_E$ is injective through degree $q-2r$
for every union $E$ of $r$ bases over $\F_Q$. Then
\[
                              Q-(2r-1)t-1
\]
is the largest degree $D$ through which multiplication by $P_E^t$ is injective at truncation
$Q$ for every such $E$. It is also the largest $D$ such that evaluation on $U$ determines
every polynomial of degree at most $D$, for every choice of $r$ invertible matrices and of
forbidden sets of size at most $t$. This applies to two bases for $q\ge4$ and to three for
$q\ge16$.
\end{cor}
\begin{proof}
By \eqref{residues} the first kernel of $P_E^t$ at truncation $Q$ lies in degree at
least $t(q-2r+1)=Q-(2r-1)t$. Thus \eqref{map} holds through $D=Q-(2r-1)t-1$, and
Proposition~\ref{grid} gives the interpolation statement for this $D$.

\casehead{A kernel at the next degree}
Let $n=2$. Write \eqref{pencil} with $q$ in place of $Q$, group $2r$ of its
$q+1$ factors into $r$ bases with product $P_E$, and let $h$ be the product of the remaining
factors. Then $hP_E=x^qy-xy^q$. Since $t$ is a power of $p$, the product
$h^tP_E^t=x^Qy^t-x^ty^Q$ vanishes in $B_Q(V)$. As $\deg h^t=Q-(2r-1)t<Q$, the element $h^t$
is nonzero there, and \eqref{map} fails in this degree.

\casehead{A vanishing polynomial at the same degree}
Let $T(X)=X+X^q+\cdots+X^{q^{a-1}}$ be the trace from $\F_Q$ to $\F_q$. It
is $\F_q$-linear and onto, and its kernel has $t$ elements. The selected factors have
coefficients in $\F_q$. For each of them forbid the values in the kernel of $T$. At an
allowed point $(x,y)$ every selected factor $z$ satisfies
$z(T(x),T(y))=T(z(x,y))\ne0$. The product of all $q+1$ factors vanishes on $\F_q^2$, so
that $h(T(x),T(y))=0$. The polynomial $h(T(x),T(y))$ has the leading form $h(x^t,y^t)\ne0$
and degree $Q-(2r-1)t$. Thus a nonzero polynomial of this degree vanishes on $U$. For
$n>2$ adjoin the same further coordinates to every basis. The kernel element $h^t$
and the polynomial $h(T(x),T(y))$ keep their properties. The last assertion follows from
Theorem~\ref{main:A}.
\end{proof}

\section{Which enlargements of two bases cover?}\label{smallcover}
At a prime $p\ge7$, Theorem~\ref{main:A} and
Proposition~\ref{excess} exclude vanishing if $m_2(E)\le p-4$.
Adding one more form can complete a pencil, and Wu and Peng
\cite[Theorem~3]{WP} classified vanishing at that threshold.
We allow a further $(p-5)/2$ occurrences. Recall that
$m_2(E)=\max_{T\subseteq E}(|T|-2\rk T)$.

\begin{mainthm}\label{main:F}
\resultmark{Theorem F. Vanishing products and covers}
Let $p\ge7$ be prime and let $E$ be a list of nonzero forms over
$\F_p$ with $m_2(E)\le(3p-11)/2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P_E=0$ in $B_p(V)$ if and only if $E$ contains $p$ proportional
forms or representatives of all $p+1$ directions of a plane.
\item Choose one offset for each occurrence. The resulting affine
hyperplanes cover $V^*$ if and only if they contain a complete parallel
class or all $p+1$ hyperplanes through a fixed affine subspace of
codimension two.
\end{enumerate}
The bound $(3p-11)/2$ is best possible in both parts.
\end{mainthm}

For instance, over $\F_7$ one may add any five members of a third
basis to two arbitrary bases. The added forms are independent, so they
contribute at most one label on a line and at most two in a plane.
Neither obstruction occurs. The dimension is unrestricted.

The proof combines the two methods. First, the degree bound
on each contraction by a proper flat limits the excess on that flat. Next, Lemma~\ref{witness} gives a top class in the dual,
whose short circuits are forbidden by minimality. Together
these facts force the original rank to be at most two.

Throughout this section put $b=p-2$. We write $bL$ for the
multiset with $b$ copies of each label of $L$. The girth of a
list is the smallest size of a circuit, or infinity for an
independent list.

\subsection{A restriction on nonzero groups}
For a sublist $A$ of a list $L$ put $\sigma(A)=2\rk A-|A|$.

\begin{lemma}\label{girthclass}
Let $L$ consist of $M$ nonzero labels spanning a space of dimension $k_0$.
Suppose $H^j(bL,p l)\ne0$ for an integer $l$. Put
\[
           d=k_0-j,\qquad a=2d+2l-M .
\]
Assume $a\le p-5$, the girth of $L$ is at least $5+a$, and
$\sigma(A)>a$ for each dependent sublist $A$. Then $L$ is independent,
$j=0$ and $M=a$.
\end{lemma}
\begin{proof}
First $a\ge0$. Apply Theorem~\ref{centralbound} with $s_i=2$ and
$a_i=p/2$. These weights satisfy \eqref{cross}, since
$2|T|>hp$ implies $|T|\ge2(h+1)$ for $p\ge7$.
Rearrangement of \eqref{cohbound} gives
\[
              \max_J(|L\cap J|-2\dim J)\ge -a .
\]
If $a<0$, a maximizing $J$ gives a dependent sublist $A=L\cap J$
with $\sigma(A)\le a$, a contradiction.

Induct on dimension. If $L$ is independent, the line complexes have
cohomology represented by $1$ and $x^{b-1}\dd x$. Thus $pl=(p-2)j$,
so $p\mid j$ and $a=M-4j/p$. A positive $j$ would give
$a\ge p-4$, which is impossible. This also covers dimension zero.

Otherwise choose a label $x$ on a circuit. It is a noncoloop and is
alone on its line since the girth is at least five. Add copies of $x$
up to saturation as in Section~\ref{central}.

\casehead{Nonzero cohomology at saturation}
The unrestricted line has cohomology only in weights $pq$ with
$q\ge\epsilon$ in exterior degree $\epsilon=0,1$. Some projected
group has
\[
       M'=M-1,\quad d'=d-1+\epsilon,\quad l'=l-q,\quad
                       a'=a-1+2\epsilon-2q\le a-1 .
\]
A projected dependent sublist lifts, on adjoining $x$, to a dependent
sublist with rank and size each increased by one. Its $\sigma$ therefore
increases by one. The projected list inherits the strict condition
at $a'$, and its girth drops by at most one. Induction makes it
independent, whereas $M-1>k_0-1$.

\casehead{A group that vanishes at saturation}
At some step, after $t\ge0$ previous additions, a quotient group in
degree $j-1$ is nonzero. Choose a summand of \eqref{hyperquot} with
exterior indicator $\epsilon$. Apply Lemma~\ref{eulerres} until the
weight is divisible by $p$. Let $N$ be the total number of original
labels removed, starting with the outside labels in the first
restriction. We have $N\ge2$ since the first hyperplane misses $x$
and $x$ is a noncoloop. The first restriction lowers exterior degree
by $1+\epsilon$ and rank by one. Subsequent restrictions lower both
by one. Consequently
\begin{align*}
 M'&=M-N,\qquad d'=d+\epsilon,\qquad
 p l'=p l-(p-2)N-t-\epsilon,\\
 2N&=ph+t+\epsilon,\qquad
 l'=l-N+h,\qquad a'=a-N+2h+2\epsilon
\end{align*}
for some integer $h$. We have $N\ge2h+2\epsilon$. For $h\le0$
use $N\ge2$, and for $h\ge1$ use $(p-4)h+t\ge3\epsilon$.
Thus $a'\le a$, and the two sublist hypotheses persist. Induction
gives $M'=a'$ and $j'=0$, so $a'=d'\ge\epsilon$. Since $L$ was
dependent, its girth bound now gives
\[
        a+5\le M=N+a'=a+2h+2\epsilon .
\]
Hence $h\ge2$. On the other hand
\[
       ph+\epsilon\le2N=2a+4h+4\epsilon-2a'
                          \le2a+4h+2\epsilon ,
\]
so $(p-4)h\le2a+\epsilon\le2p-9<2(p-4)$. This contradiction
completes the induction.
\end{proof}

\subsection{The rank of a minimal vanishing product}
\begin{proof}[Proof of Theorem~\ref{main:F}\textup{(i)}]
Both listed configurations give zero, by truncation and \eqref{pencil}.
For the converse choose a deletion-minimal vanishing sublist $D$ of
length $m$ and rank $n$, with index set $I$. Write
$e(A)=|A|-2\rk D_A$. A flat contains all labels in its span.

\casehead{Proper flats}
Every vanishing list has $m_2\ge p-3$ by Proposition~\ref{excess}
and Theorem~\ref{main:A}. By Lemma~\ref{split} at degree zero, the product on $D/A$ vanishes
for each proper flat $A$, since the product on $A$ survives by
minimality. Thus $m_2(D/A)\ge p-3$. Adjoin to $A$ a sublist
realizing this maximum. The contraction rank formula gives
\begin{equation}\label{flatbound}
 e(A)\le m_2(D)-(p-3)\le(p-5)/2 .
\end{equation}
The same bound holds on every nonspanning sublist by taking its closure.

\casehead{The trace restriction}
The dual list $E$ of $D$ has girth at least $p$. Its relations are
precisely evaluations of $D$ by linear functionals. A nonzero
functional on $\Span D$ seeing fewer than $p$ labels would give a
surviving coefficient at the highest transverse power, since the
product on its kernel survives by minimality. This is impossible.

Apply Lemma~\ref{witness} with $s_i=2$. Here $j=1$, the dual
dimension is $m-n$, and $N=|S|$ labels are removed. By
\eqref{terminaltrace} the resulting restriction $L$ of size
$M=m-N$ has nonzero top cohomology at weight $pl$, with
\[
       2N=ph+1+c,\qquad h\ge1,\qquad
       pl=p(m-n)-1-(p-2)N-c=p(m-n-N+h).
\]
In particular $N-2h=((p-4)h+1+c)/2\ge(p-1)/2$ by integrality.
Since $d=0$ in Lemma~\ref{girthclass}, its parameter is
\[
        a=2l-M=m-2n-(N-2h)\le p-5 .
\]
The girth is at least $p\ge5+a$. If $B$ is any dependent sublist
of $L$, put $A=I\del B$. The rank formula
$\rk E_B=|B|-n+\rk D_A$ follows by restricting primal relations to
the coordinates in $B$. Thus $A$ is nonspanning and
\[
    \sigma(B)=m-2n-e(A)\ge m-2n-(p-5)/2>a .
\]
Lemma~\ref{girthclass} forces exterior degree zero. As this is the
top degree and the list has no zero labels, $L$ is empty. Its weight
is zero, so $N=m$, $h=n$ and
\[
               pn+1+c=2m\le4n+3p-11 .
\]
It follows that $(p-4)n\le3p-13<3(p-4)$, giving $n\le2$.

\casehead{One or two dimensions}
In rank one the product must contain $p$ proportional forms.
In rank two write $P_D=X^p A+Y^p B$ with $A,B$ homogeneous of degree
$u=m-p$. Since $m\le4+(3p-11)/2$, we have $0\le u\le(p-3)/2$.
At every projective zero of $P_D$ over $\F_p$ the form $XA+YB$
vanishes. If this form is identically zero, then $A=YC$, $B=-XC$
and the full pencil divides $P_D$.

Suppose instead that $XA+YB\ne0$. The number of distinct directions
is at most $u+1$. If $A,B$ are linearly dependent, $P_D$ has a
$p$th-power linear factor. Otherwise suppose all multiplicities
$b_z$ are below $p$. Complete each $z$ to coordinates $z,H$.
Modulo $z^{b_z}$ the expression $X^pA+Y^pB$ reduces to
$H^p(\alpha A+\beta B)$ with $(\alpha,\beta)\ne(0,0)$.
Thus $z^{b_z}\mid\alpha A+\beta B$. Applying Lemma~\ref{jac}
to $A,B$ gives
\[
        2u-2\ge\sum_z(b_z-1)\ge m-(u+1)=p-1,
\]
contrary to $u\le(p-3)/2$.
\end{proof}

\subsection{Affine covers}
\begin{proof}[Proof of Theorem~\ref{main:F}\textup{(ii)}]
Both configurations cover. Conversely remove duplicate affine
hyperplanes, which cannot increase $m_2$. A cover gives a zero
product of its linear parts in $B_p(V)$ by the leading-term argument
of Proposition~\ref{grid}. If $p$ proportional forms occur, their
offsets after normalization are distinct, so they give a complete
parallel class. Otherwise part (i) gives a pencil of directions
in a two-dimensional space $U\le V$.

Let $A$ consist of all labels in $U$. Since $|A|\ge p+1$,
\[
 m_2(E/A)\le m_2(E)-(|A|-4)\le(p-5)/2\le p-4 .
\]
The product on $E/A$ survives by Theorem~\ref{main:A} and
Proposition~\ref{excess}. Every point of $U^*$ therefore lifts to a
point of $V^*$ avoiding all hyperplanes outside $A$. Indeed, on its
fiber the remaining equations have linear parts $E/A$ and arbitrary
offsets. Hence the lines from $A$ cover the affine plane $U^*$.

Adjoin the line at infinity to this plane cover and dualize. The
resulting set of at most $|A|+1\le(3p-1)/2$ points meets every line
of $\mathrm{PG}(2,p)$. By Blokhuis's theorem \cite{Bl}, a blocking
set of size less than $3(p+1)/2$ contains a line. Dualizing back gives
a complete pencil of projective lines. If its center lies at infinity
this yields a complete affine parallel class. A finite center gives all
$p+1$ affine lines through it. Pulling them back to $V^*$ gives
the required hyperplanes.
\end{proof}

\subsection{Sharpness for both assertions}
Put $b_0=(p-1)/2$. The projective triangle gives the product
\begin{equation}\label{trianglecover}
 XYZ(X^{b_0}-Y^{b_0})(Y^{b_0}-Z^{b_0})(Z^{b_0}-X^{b_0}).
\end{equation}
Each difference splits into $b_0$ distinct linear factors over $\F_p$.
The full list consists of $3(b_0+1)$ distinct directions, with $b_0+2$
on each coordinate plane. Any other plane meets each coordinate plane
in a line and so contains at most three directions of the list.
Consequently there is no full pencil and
$m_2=3(b_0+1)-6=(3p-9)/2$, exactly one above the bound in
Theorem~\ref{main:F}. The Vandermonde expansion has exponents
$1,b_0+1,2b_0+1$ in some order in each term. Since $2b_0+1=p$,
the product vanishes in the truncated ring. The zero offsets also give
a cover, since three nonzero field elements have $b_0$th powers
in $\{1,-1\}$ and two of those powers must coincide. This cover has
neither a complete parallel class nor a concurrent pencil.

\subsection{The remaining prime-field question}\label{remarks}
For $p>2r-1$, must every list of density at most $r$ act injectively
through degree $p-2r$ at truncation $p$? Theorem~\ref{main:C}
gives that range for all sufficiently large primes relative to $r$.
Can the sufficient lower bound on $p$ be made linear in $r$?

For $r=3$ the first unresolved primes in these arguments are
$7,11,13$. At $11$ and $13$ Theorem~\ref{main:B} guarantees interpolation through degrees one and two, respectively.
At seven the target itself is degree one. The classification
allows five independent labels from a third basis, while the
full third basis in arbitrary dimension remains out of reach here.
Lemma~\ref{witness} suggests asking which top classes actually
arise from the coefficient in \eqref{chosen}. A vanishing theorem
for just those classes would suffice.

For degree zero alone, can the sufficient condition $p\ge4r-3$
be lowered to $p>2r-1$? The restriction on the weights at the end of
Section~\ref{linear} shows why a direct application of the
zero-deficiency test stops at the present bound.

\section*{AI disclosure}
The author used ChatGPT, including Astra 6.3, to assist with proof
development, manuscript preparation and computational checks.

\begingroup\microtypesetup{expansion=false}

\endgroup

\end{document}